\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{bracerightbigg}{007D}
\fi
\usepackage[a4paper,margin=29mm,top=26mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Mark Gladden - Astra 6.3},
 pdftitle={Ancestry and the order of increments in branching random walks on groups}]{hyperref}
\hypersetup{pdfsubject={Probability (math.PR), Group theory (math.GR), Information theory (cs.IT)},
 pdfkeywords={branching random walk, empirical R\'enyi entropy, occupancy, random walks on groups, wreath products, rapid decay, large deviations}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathrm I}
\newcommand{\B}{\mathrm B}
\newcommand{\Rstep}{\mathsf R}
\newcommand{\Lstep}{\mathsf L}
\newcommand{\sw}{\mathsf t}
\newcommand{\ps}{\psi}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\calP}{\mathcal P}
\title{\vspace{-1.4em}\bfseries Ancestry and the order of increments\\
in branching random walks on groups}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
A branching random walk can occupy exponentially fewer sites than an
independent sample of the same exponential size. For each order in
$[0,1)$, we construct a walk and its inverse whose
endpoint probabilities agree up to inversion at every time. Only the
inverse walk attains the independent growth rate of the raw power
sum of particle counts. The independent rate itself falls strictly
below the prediction from ordinary R\'enyi pressure. Both gaps hold
from order zero through the prescribed order, disproving a conjecture
of Fellin, Kl\"otzer and Sava-Huss. For finite step support and a
supercritical offspring law of finite variance, we show on survival
that either orientation maximizing the upper occupancy rate recovers
the entire independent upper curve at that growth. Both orientations
recover it above its initial plateau. When occupancy falls short of
pressure, the pressure minimizer gives the exact order at which
the shortfall ends. We prove existence of the rates
on wreath products over the line with subexponential lamp growth.
A two-set product bound yields equality with pressure, with logarithmic
error in the raw logarithms on groups of rapid decay. In a symmetric
example the two sampling models have equal rates strictly below pressure.
\end{abstract}

\section{Three growth rates}\label{sec:intro}

How much does a generation of a branching random walk remember about
the order of its steps? A single particle has the ordinary walk law.
Reversing and inverting a word changes its endpoint by inversion, so
it preserves the list of endpoint probabilities. In a tree, the
particles sharing an early part of that word must all descend from the
ancestors that realized it. This restriction can change even the
exponential rate of the number of occupied sites.

Let $\mu$ have finite support $S$ on a countable group $G$, with
identity $e$. Write $Y_j=X_1\cdots X_j$ for the right walk from $e$
with independent increments of law $\mu$, and $p_j=\mu^{*j}$.
Fix $\rho=e^s>1$. We compare the following experiments at time $n$.
In the independent model $\I$ we sample $\lfloor\rho^n\rfloor$
independent points of law $p_n$. Rows may be coupled arbitrarily.
In the branching model $\B$ we start with one particle and label the
edges of a Galton--Watson tree independently with law $\mu$,
independently of the tree. The offspring number $\xi$ has mean $\rho$
and finite second moment. We work on survival, which is automatic
when $\xi\ge1$. Each vertex has position the product of the labels
from the root in chronological order. We count only generation $n$.

Let $C_n(x)$ count particles at $x$ and $Z_n=\sum_x C_n(x)$ in the
experiment in question. With natural logarithms set
\[
 U_n(\alpha)=\sum_{x:C_n(x)>0} C_n(x)^\alpha,\qquad 0\le\alpha\le1.
\]
Thus $U_n(0)$ counts occupied sites and $U_n(1)=Z_n$. For $\alpha<1$
the empirical R\'enyi entropy is
\begin{equation}\label{eq:normal}
 H_\alpha(C_n/Z_n)=
 \frac{\log U_n(\alpha)-\alpha\log Z_n}{1-\alpha}.
\end{equation}
Here $\log Z_n=ns+O(1)$ almost surely on survival. Using $\rho^n$
in place of $Z_n$ in the power sum of normalized counts changes the
numerator by $O(1)$. The raw endpoint $\alpha=1$ concerns population
only. Shannon entropy requires a separate analysis.

Write $\mu^+=\mu$ and $\mu^-=\check\mu$, where
$\check\mu(g)=\mu(g^{-1})$. For independent $X_j$ of law $\mu$,
the reversed list $X_n^{-1},\ldots,X_1^{-1}$ has product
$Y_n^{-1}$ and independent entries of law $\check\mu$, so
$p_n^-(x^{-1})=p_n^+(x)$. Denote the almost sure upper rates
$\limsup_{n\to\infty} n^{-1}\log U_n(\alpha)$ by $i_\alpha$ in $\I$ and $b_\alpha^\pm$
in $\B$ with the indicated law. These numbers are deterministic by
Theorem~\ref{th:transfer} below. The notation suppresses $s$ and
also denotes limits when they exist.

The third rate comes from the ordinary walk. On $0\le q\le1$ put
\begin{equation}\label{eq:pressure}
 \ps_n(q)=\log\sum_{x:p_n(x)>0}p_n(x)^q,\quad
 \ps(q)=\lim_{n\to\infty}\frac{\ps_n(q)}n,\quad
 \calP_\alpha(s)=\min_{\alpha\le q\le1}\{qs+\ps(q)\}.
\end{equation}
The support convention includes $q=0$. Convolution and subadditivity
of the $q$-power give subadditivity of $\ps_n$ in time. The limit is
the infimum of the normalized functions. It is uniform in $q$ since
$0\le-\log p_n(Y_n)\le Cn$ for
$C=\max(1,-\log\min_{x\in S}\mu(x))$, so these convex functions are
$C$-Lipschitz. We will show
\begin{equation}\label{eq:order}
 b_\alpha^\pm\le i_\alpha\le\calP_\alpha(s).
\end{equation}
The two inequalities have different sources.

\begin{main}[Orientation]\label{th:orient}
Fix $s>0$. Almost surely on survival, simultaneously for
$0\le\alpha\le1$,
\begin{equation}\label{eq:orientation}
 i_0=\max(b_0^+,b_0^-),\qquad
 i_\alpha=\max\{i_0,b_\alpha^\sigma\}\quad(\sigma=+,-).
\end{equation}
More precisely, if $b_0^{-\sigma}<i_\alpha$, then along every
sequence of lengths on which the independent normalized logarithm
tends to $i_\alpha$, the branching one with sign $\sigma$ does too.
\end{main}

A single choice maximizing occupancy therefore works at all orders.
Whenever $i_\alpha>i_0$ both signs work, even along the
same maximizing sequences. For a symmetric law the upper curves
coincide. At a tie on the plateau the theorem alone gives no
convergence or comparison at every sufficiently large length.

\begin{main}[Limits on the line]\label{th:line}
Let $F$ be finitely generated of subexponential word growth. For every
finitely supported law on the restricted wreath product $F\wr\Z$ all
three empirical upper rates $i_\alpha,b_\alpha^+,b_\alpha^-$ are limits
almost surely on survival, simultaneously for $0\le\alpha\le1$.
The convergence of the normalized
raw logarithms is uniform in the order.
\end{main}

\begin{main}[Chronology and two strict gaps]\label{th:gaps}
For each $0\le\alpha_0<1$ there is a finite lamp group $F$, a finitely
supported law generating $F\wr\Z$ as a semigroup, and a deterministic
number of children such that, in limits,
\[
 b_\alpha^+< i_\alpha=i_0=b_\alpha^-<\calP_\alpha(s)
       \qquad(0\le\alpha\le\alpha_0).
\]
The inverse law recovers $i_\alpha$ for all orders in $[0,1]$.
There is a unique minimizer $q_*$ of $qs+\ps(q)$ on $[0,1]$,
with $\alpha_0<q_*<1$. The independent rate is strictly below
pressure for $\alpha<q_*$, and both orientations and the independent
model attain pressure for $\alpha\ge q_*$.
For the example in Section~\ref{sec:lamp} with $c=1$, $N=4096$ and
$\rho=16\,781\,312$, throughout $0\le\alpha\le 1/5$ one has
\[
 i_\alpha-b_\alpha^+>0.74978,\qquad
 \calP_\alpha(s)-i_\alpha>0.01482
\]
in nats per step.
\end{main}

For the positive result let $S^{\le n}=\bigcup_{j=0}^n S^j$,
where $S^0=\{e\}$. Suppose that for some integer $\ell_n\ge0$ and
$d_n\ge0$,
\begin{equation}\label{eq:join}
 |E S^{\le\ell_n} F|\ \ge\ e^{-d_n}|E|\,|F|
 \qquad(\varnothing\ne E,F\subseteq S^{\le n}).
\end{equation}
Write $K_n=d_n+\ell_n+\log(n+2)$.

\begin{main}[No loss under product growth]\label{th:noloss}
Let $\mathcal N$ be any set of lengths at which \eqref{eq:join}
holds with the given costs. In either experiment and either
orientation, almost surely on survival, for all sufficiently large
$n\in\mathcal N$,
\begin{equation}\label{eq:finitepower}
 \log U_n(\alpha)=
 \min_{\alpha\le q\le1}\{qns+\ps_n(q)\}+O(K_n)
 \qquad(0\le\alpha\le1)
\end{equation}
uniformly in $\alpha$. If \eqref{eq:join} holds at all large
lengths with $K_n=o(n)$, then
$b_\alpha^+=b_\alpha^-=i_\alpha=\calP_\alpha(s)$ in limits.
If it holds at all large lengths with $K_n=O(\log(n+2))$, then
$\log U_n(\alpha)=n\calP_\alpha(s)+O(\log(n+2))$. This last
conclusion holds for every finitely supported law on a group of rapid
decay.
\end{main}

Inversion reverses the order of the two sets in \eqref{eq:join},
so the same constants apply. The hypothesis permits many representations
of a single product. It requires only enough distinct outputs.

\subsection*{Relation to the entropy problem}
Brieussel, Kaiser, Kl\"otzer and Sava-Huss \cite[Theorems 1 and 2]{BKKS}
study the Shannon rate in both experiments. For $0\le\alpha<1$,
Fellin, Kl\"otzer and Sava-Huss \cite[Theorems 1.1(2) and 1.2(2)]{FKS}
use the same right walk with finite step support and the same
independent sample size. For branching they assume finite offspring
second moment and $\Prob(\xi=0)=0$. In their notation
$\Lambda(t)=\ps(1-t)$ on $[0,1]$, and their equations (30) and (55) give
\[
 \Psi_\alpha(s)=\frac{\calP_\alpha(s)-\alpha s}{1-\alpha}
 =s-\frac{\sup_{0\le t\le1-\alpha}\{ts-\Lambda(t)\}}{1-\alpha}.
\]
They prove convergence to $\Psi_\alpha(s)$ if $\Lambda$ is
differentiable on $(0,1-\alpha)$, if
$s\notin(\Lambda'_+(0),\Lambda'_-(1-\alpha))$, or if $s$ equals
either one-sided derivative of $\Lambda$ at some $t\in(0,1-\alpha)$.
Here $\Lambda'_+(0)$ is the ordinary Shannon rate. Indeed
$H(p_n)/n$ tends to its infimum by subadditivity of entropy.
It is the right derivative of $\ps_n(1-t)/n$ at zero.
Pass to the limit in the tangent inequality for one bound,
and use $\Lambda(t)\le\ps_n(1-t)/n$ with equality at zero for
the other.

They ask in \cite[\S6]{FKS} whether interior nondifferentiability
occurs and conjecture equality for both models when
$\Lambda'_-(t)<s<\Lambda'_+(t)$ at $0<t<1-\alpha$.
Theorem~\ref{th:gaps} gives such corners and strict failure for both
models, within their hypotheses. Proposition~\ref{prop:corner}
verifies the strict slope condition from the gap. The corners
of ordinary R\'enyi entropy in \cite[Theorem A]{Above} concern
orders greater than one. Theorem~\ref{th:noloss}
needs no differentiability assumption and makes no assertion that
corners occur on groups of rapid decay.

There is an exact symbolic precedent. On a regular $k$-ary tree ($k\ge2$)
with letter probabilities $p_i$, give column $j$ of a random square
matrix weight $1/k$ in the row of child $j$'s letter, and zeros
elsewhere. Pad to size $m\ge\max(k,|S|)$ with inactive entries.
Use independent matrices at the vertices. The projected conservative
cascade has cylinder masses $k^{-n}$ times the counts of \emph{words}.
In Barral and Feng's notation \cite[(2.4), (3.1), Corollary 3.4 and
Theorem 3.6]{BF}, $T(v)=(v-1)\log_m k$ and
$m^{-T_i(v)}=(kp_i)^{1-v}$ on active rows. There are exactly $k$
positive entries, $T$ is finite with $T'(1)=\log_m k>0$, and
the Legendre value at this constant slope is $\log_m k$, so
$q_c=\infty$. For $\alpha>0$ and $\alpha\le v\le1$, set
$q=\alpha/v$. Each active summand in their projected formula is
$p_i^\alpha m^{-\alpha T_i(v)/v}=k^{q-\alpha}p_i^q$.
Restoring the raw normalization gives
$\min_{\alpha\le q\le1}(q\log k+\log\sum_i p_i^q)$, with the
support formula at zero. This covers distinct products at every fixed
length. When words merge, one must sum their masses before taking
powers. Precisely this issue arises in our examples.

\subsection*{Plan}
Section~\ref{sec:cap} compares both experiments to deterministic
capacities. Section~\ref{sec:reverse} proves the orientation theorem
by cutting a word at an excursion of its information below a terminal
level. Section~\ref{sec:line} proves existence by a spatial replication
argument and gives a variational formula. Sections~\ref{sec:lamp}
and~\ref{sec:count} construct and quantify the two strict gaps.
Sections~\ref{sec:finite} and~\ref{sec:geo} prove the product theorem
and give geometric applications. Section~\ref{sec:sym} exhibits
a symmetric law with equal empirical limits strictly below pressure.

\section{From particle counts to prefix constraints}\label{sec:cap}

Let $P$ denote product measure on words, $[w]$ the product of $w$,
and $P(u)$ the probability of a prefix $u$. For $0<r\le1$ and
either step law define
\begin{align}
 h_n^{r,\I}(x)&=1\wedge r\rho^n p_n(x),\nonumber\\
 h_0^{r,\B}&=r\delta_e,\qquad
 h_j^{r,\B}(x)=1\wedge\rho\sum_{g\in S}\mu(g)h_{j-1}^{r,\B}(g^{-1}x).
 \label{eq:rec}
\end{align}
For $X=\I,\B$ put
\[
 m_n^X(r;s)=\sum_x h_n^{r,X}(x),\qquad
 A_n^X(\alpha;s)=\max_{0<r\le1}r^{-\alpha}m_n^X(r;s).
\]
We often suppress the model and growth. Write $I_n(s)=m_n^\I(1;s)$
and $B_n(s)=m_n^\B(1;s)$.

\begin{lemma}[Capacity at one target]\label{lem:cap}
Among weights $0\le W(w)\le r$ on length-$n$ words impose, for each
prefix $u$ of length $k$ and each target $x$,
\begin{equation}\label{eq:cap}
 \rho^{n-k}\E_P[W\ind_{\{Y_n=x\}}\mid u]\le1.
\end{equation}
Then $\max\rho^n\E_P W=m_n^\B(r)$. Imposing only the constraint
at $k=0$, in addition to the weight bound, gives $m_n^\I(r)$.
In each case the maxima at the individual targets are simultaneous.
\end{lemma}

\begin{proof}
Full words belonging to different targets are disjoint, with separate
budgets through a common prefix. At target $x$, after first letter $g$
the remaining target is $g^{-1}x$. Combine the best remaining weights
by averaging over $g$ and multiplying by $\rho$. Scale them together
down to the cap at the root if needed. This is \eqref{eq:rec} by
backward induction, with the stated leaf bound. Keeping only the root
and leaf gives the other formula.
\end{proof}

In particular, an event whose length-$k$ prefixes have total
probability at most $p$ and which admits at most $D$ relative
completions in the group per such prefix contributes at most
\begin{equation}\label{eq:cut}
 \rho^k p D
\end{equation}
to branching mass. Sum \eqref{eq:cap} over the possible targets at
each prefix. We may use a different fixed cut for each class in a
partition without any stopping-time hypothesis.

Both arrays are linear for $r\le\rho^{-n}$ at length $n$, with
total $r\rho^n$, so the maximum may be taken on $[\rho^{-n},1]$.
Both totals increase with $r$ and $m_n(\lambda r)\ge\lambda m_n(r)$
for $0<\lambda\le1$. At fixed $r$ each total is nondecreasing in
$n$. Indeed the convolution of the old array with $\mu$ on the left
is bounded by the new array in each case. Also
$m_{n+1}^\B(r)\le\rho m_n^\B(r)$. Dropping constraints gives
$h_n^{r,\B}\le h_n^{r,\I}$. For every $\alpha\le q\le1$,
\begin{equation}\label{eq:major}
 A_n^\B(\alpha)\le A_n^\I(\alpha)
 \le \sum_{x:p_n(x)>0}\min\{\rho^np_n(x),(\rho^np_n(x))^\alpha\}
 \le e^{qns+\ps_n(q)}.
\end{equation}
The middle expression optimizes separately at each site. These
observations hold also at growth $s=0$.

\subsection{An almost sure comparison at the original length}

Pemantle and Peres \cite[Theorem 1.1 and \S5]{PP} compare polar
sets on equal-mean trees with no deaths and finite offspring
variance. In the present problem one needs
many targets simultaneously. For independent samples see
\cite[Lemma 4.4 and \S4.5]{FKS} for the site expression in
\eqref{eq:major}. Related-pair estimates and amplification over
descendant subtrees appear in \cite[\S\S4.3--4.4]{FKS}. Here the
optimal weights themselves control pair collisions.

\begin{theorem}\label{th:transfer}
Put $T_n(r)=\sum_x(1\wedge r C_n(x))$. Almost surely, on survival
in the tree case, eventually
\begin{align}
 \log T_n(r)&=\log m_n(r)+O(\log(n+2)) &&(0<r\le1),\label{eq:T}\\
 \log U_n(\alpha)&=\log A_n(\alpha)+O(\log(n+2))
                  &&(0\le\alpha\le1).\label{eq:U}
\end{align}
The errors are simultaneous in the indicated variables.
\end{theorem}

\begin{proof}
In the tree case $Z_n/\rho^n$ converges almost surely and in $L^2$
to a limit of mean one. Indeed the squared $L^2$ norms of its
martingale differences are $\var(\xi)\rho^{-j-2}$ for the step
$j\to j+1$. The probability that the limit vanishes solves
$z=\E z^\xi$ by the branching property and is less than one.
It is the extinction probability, since iteration of the generating
function from zero yields the smallest fixed point and strict
convexity gives at most one below one. Thus $Z_n/\rho^n$ stays
between positive finite random bounds eventually on survival. In
$\I$ this ratio tends to one.

Use the dyadic points of $[\rho^{-n},1]$ together with both ends.
For $\I$, Jensen gives $\E T_n(r)\le m_n(r)$. For $\B$, each
clipped count is bounded by one and by the sum of the corresponding
clipped counts in translated child subtrees. Taking expectations
and iterating gives the same bound. Markov's inequality at factor
$n^4$ and summability over the $O(n+1)$ grid points give the upper
bound in \eqref{eq:T}. Estimates between grid points lose at most a
factor two by scaling. For $r\le\rho^{-n}$ use
\begin{equation}\label{eq:total}
 1\wedge rZ_n\le T_n(r)\le rZ_n .
\end{equation}

For the branching lower bound fix length $j$ and $r\ge\rho^{-j}$.
With $h_i=h_i^{r,\B}$ put $a_i=h_i/(\rho\,\mu*h_{i-1})$ pointwise,
taking zero at a zero denominator. Give a path the weight
\[
 W_j=r\prod_{i=1}^j a_i(X_{j-i+1}\cdots X_j).
\]
Dropping any prefix can only increase this weight when recalculated
on the suffix. Conditioning on the first increment proves inductively
$\rho^j\E_P[W_j\ind_{\{Y_j=x\}}]=h_j(x)$.
Let $D_x$ be the sum of particle weights at $x$,
$D=\sum_x D_x$, $Q=\sum_x D_x^2$, $m=m_j(r)\ge1$, and
$c=\E[\xi(\xi-1)]/\rho^2$. Then
\begin{equation}\label{eq:mom}
 \E D=m,\qquad \E D^2\le m+cjm^2,\qquad \E Q\le m+cjm.
\end{equation}
Diagonal terms cost at most $m$. Distinct ordered pairs with last
common ancestor at level $k<j$ have expected number
$\rho^k\E[\xi(\xi-1)]\rho^{2(j-k-1)}=c\rho^{2j-k}$.
Given the tree and the entire first line of descent, the second
line has a fresh suffix of length $l=j-k$. Dropping its shared
prefix bounds its conditional mean weight by $\rho^{-l}m_l(r)$.
For a collision, if the shared product is $g$ and the first
endpoint is $x$, the conditional contribution is bounded by
$\rho^{-l}h_l(g^{-1}x)\le\rho^{-l}$. The first line has mean
$\rho^{-j}m$. Thus the pairs at level $k$ cost at most
$cm\,m_l(r)\le cm^2$ for $\E D^2$ and $cm$ for $\E Q$.
This calculation is unconditional on survival.

Paley--Zygmund gives $\Prob(D\ge m/2)\ge1/[4(1+cj)]$.
By Markov's inequality we may also require $Q\le8(1+cj)^2m$
with joint probability at least $1/[8(1+cj)]$. Since $D_x\le rC_j(x)$,
Cauchy--Schwarz yields on this event
\[
 T_j(r)\ \ge\ \sum_x\frac{D_x}{1+D_x}
 \ \ge\ \frac{D^2}{D+Q}\ \ge\ \frac{m}{36(1+cj)^2}.
\]
For total length $n$ take $k=\lceil 8\log n/s\rceil$, $j=n-k$.
Eventually $Z_k\ge n^4$ on survival. Conditional on the past at $k$,
the subtrees are independent. On $\{Z_k\ge n^4\}$ the conditional
probability that all fail at a given length-$j$ grid point is at most
$\exp(-n^4/[8(1+cj)])$. This bound is summable even after the grid
union. We use it on the size event before restricting to survival.
A successful translated subtree suffices for each scale, since
$m_n(r)\le\rho^k m_j(r)$. On $\rho^{-n}\le r<\rho^{-j}$ use
$m_n(r)\le\rho^k$ and \eqref{eq:total}.

In $\I$, let $H_x=1-(1-r)^{C_n(x)}$ with $H_x=0$ at zero count.
Then $\sum_x H_x\le T_n(r)$ and
$\E H_x=1-(1-rp_n(x))^{Z_n}$. Its sum over $x$ lies between
$(1-e^{-1})m_n(r)/2$ and $m_n(r)$. Distinct terms have nonpositive
covariance by the multinomial generating function and
$1-rp_n(x)-rp_n(y)\le(1-rp_n(x))(1-rp_n(y))$.
The variance of the sum is at most its mean. Chebyshev's inequality
on grid points with $m_n(r)\ge n^4$ now gives summable failure
probabilities after a union bound. For smaller totals on the grid
use \eqref{eq:total}. This proves \eqref{eq:T}.

Finally $r^{-\alpha}T_n(r)\le U_n(\alpha)$ for every scale.
Group the positive counts in bins $2^h\le C_n(x)<2^{h+1}$
and use $r=2^{-h}$ in each. The reverse comparison with the
supremum over scales costs at most twice the number of bins,
$O(n+1)$ eventually. This proves \eqref{eq:U}.
\end{proof}

Equations \eqref{eq:U} and \eqref{eq:major} prove \eqref{eq:order}.
All subsequent claims about rates can thus be proved for deterministic
arrays. The comparison holds on any coupling, on the event of
survival of the trees being compared.

\begin{remark}[Only a finite mean]\label{rem:trunc}
The error in \eqref{eq:U} can be replaced by $o(n)$ on survival
assuming only $1<\E\xi<\infty$. For the upper bound use the same
expectation argument on the grid and $\E Z_n=\rho^n$ to get
$Z_n\le n^3\rho^n$ eventually. Below the grid, $T_n(r)\le rZ_n$
suffices. For the lower bound truncate each family at $M$ children
in a fixed ordering, with mean $\rho_M=e^{s_M}>1$. Almost surely
on survival a vertex starts a surviving truncated tree. Indeed
$Z_k\to\infty$ on survival. If deaths are possible, infinitely
many returns to a bounded positive size would give a fixed positive
chance of extinction at every such visit. Without deaths, monotonicity
and a positive chance of increase suffice. Given the past at $k$,
the chance that no truncated tree there survives is $(1-p_M)^{Z_k}$
with $p_M>0$. Restrict first to $Z_k\ge L$ and then let $k,L$
tend to infinity in this order. Apply the theorem simultaneously
to the countably many possible subtree roots and truncations.
A surviving subtree starting at depth $k$ gives the lower comparison
with $A_{n-k}^\B(\alpha;s_M)$. By \eqref{eq:rec},
$A_n^\B(\alpha;s)\le e^{n(s-s_M)+ks_M}A_{n-k}^\B(\alpha;s_M)$.
Let $M\to\infty$. This also gives $\log Z_n=ns+o(n)$ at order one.
\end{remark}

\section{Reversal and the occupancy plateau}\label{sec:reverse}

For a word $w$ put $L(w)=-\log p_{|w|}([w])$ and
$F_j=L(X_1\cdots X_j)-sj$, with $L(\varnothing)=F_0=0$.
The inequality $L(uv)\le L(u)+L(v)$ follows by requiring the two
specified products in the convolution. In particular
\begin{equation}\label{eq:sign}
 s(j-a)-L(X_{a+1}\cdots X_j)\le F_a-F_j,\qquad
 F_{j+1}-F_j\le C.
\end{equation}
There is no corresponding constant bound needed for downward jumps.

For length $n$ define the endpoint deficit $d=(-F_n)_+$ and
\[
 D^+=\max_{0\le j\le n}\{sj-L(X_{n-j+1}\cdots X_n)\},
 \qquad D^-=\max_{0\le j\le n}(-F_j).
\]
The last $j$ letters of the reversed, inverted word have product
$Y_j^{-1}$ and information $-\log p_j^-(Y_j^{-1})=L(X_1\cdots X_j)$.
Thus $D^-$ is the suffix deficit for $\check\mu$, evaluated on
the same probability space. Both deficits dominate $d$. For
$t=1-\alpha$ put
\[
 J_n(\alpha)=\rho^n\E_P e^{-td},\qquad
 V_n^\pm(\alpha)=\rho^n\E_P e^{-tD^\pm}.
\]
In particular $J_n(0)=I_n$, and all three quantities equal one at
length zero. With $c_n=e(1+\lceil ns\rceil)$ we have
\begin{equation}\label{eq:deficits}
 A_n^\I(\alpha)\le J_n(\alpha)\le c_n A_n^\I(\alpha),
 \qquad V_n^\sigma(\alpha)\le c_n A_n^{\B,\sigma}(\alpha).
\end{equation}
Indeed $W=\min(r,e^{-D^+})$ satisfies \eqref{eq:cap}. With $j$
steps remaining and relative target $x$, it is at most
$(\rho^j p_j(x))^{-1}$ on any compatible completion. Apply the same
argument to the inverse walk. With $d$ in place of $D^+$ this weight
attains the independent optimum at scale $r$. For any of the three
deficits $D$, the maximum of $e^{\alpha y-\max(y,D)}$ over $y\ge0$
is $e^{-tD}$. Taking $y=\lfloor D\rfloor$ loses at most $e$.
Sum over the possible integers with $r=e^{-y}$ to obtain
\eqref{eq:deficits}.

\begin{proof}[Proof of Theorem~\ref{th:orient}]
It suffices to show that if $b_0^+<i_\alpha$, the inverse walk
attains $i_\alpha$ along every sequence attaining it for $\I$.
For $u>0$ we claim
\begin{equation}\label{eq:dip}
 J_n(\alpha)\le e^{tu}V_n^-(\alpha)+
 \rho e^C
 \sum_{\substack{a+b+c=n-1\\a,b,c\ge0,\ b>u/C}}
 J_a(\alpha)V_b^+(0)I_c .
\end{equation}
The first term covers $D^-\le d+u$. Otherwise choose $i$ with
$F_i<-d-u$. Both $F_0$ and $F_n$ are at least $-d$. Take the
last $a<i$ and the first $j>i$ with $F_a,F_j\ge-d$.
Then $j-i>u/C$ and $F_j\le-d+C$. Delete letter $a+1$.

The first $a$ letters have endpoint deficit at most $d$.
Every nonempty suffix of the middle piece $(a+1,j]$ starts at a
vertex below $-d$ and ends at or above $-d$. Its deficit is
strictly negative before taking the positive part, by
\eqref{eq:sign}. The middle piece has $D^+=0$ and length
$b=j-a-1>u/C$. The final $c=n-j$ letters have endpoint deficit
at most $C$ since $F_j-F_n\le C$. Thus the integrand is bounded
by $e^C$ times the product of the three indicated weights.
Here the three factors on $[1,a]$, $[a+2,j]$ and $[j+1,n]$
use their own word lengths and start at the identity.
For each pair of cut locations, extend this nonnegative product to
\emph{all} words before factoring the expectation. The disjoint
slots are independent under $P$, and the deleted slot costs $\rho$.
This proves \eqref{eq:dip} without conditioning on a selected cut.

Take $u=\delta n$, $\delta>0$. By \eqref{eq:deficits} and
$i_0\le i_\alpha$, for each $\epsilon>0$ the sum with its prefactor
is bounded by
\[
 O_\epsilon((n+1)^2)
 \exp\{n(i_\alpha+\epsilon)-(i_\alpha-b_0^+)\delta n/C\}.
\]
Here a sequence of upper exponent $a$ is bounded by a constant
times $e^{(a+\epsilon)j}$ at every length $j$. For a strict gap
choose $\epsilon$ small. Along any maximizing sequence for
$J_n(\alpha)$ the sum is exponentially negligible. The first term
and \eqref{eq:deficits} now give a lower rate at least
$i_\alpha-t\delta$ for the inverse branching array along that
sequence. Send $\delta$ to zero and use domination by $\I$.
By \eqref{eq:deficits} and \eqref{eq:U}, the maximizing sequences
for $J_n$ and the independent sample agree on one probability-one
event for all orders, even for sequences chosen after sampling.
Interchanging the signs gives the other implication.

At zero either $b_0^+=i_0$ or $b_0^-=i_0$. If $i_\alpha>i_0$,
the strict hypothesis applies to both signs. If $i_\alpha=i_0$,
the second identity in \eqref{eq:orientation} follows from
\eqref{eq:order}. This proves all claims.
\end{proof}

The maximum over two directions has a precedent in Lindorfer's
bridge theorem for self-avoiding walks \cite[Theorem 3.2]{Lind}.
Here the level $F_j$ depends on time as well as the group element,
and its changes control the information of a segment only in the
one direction \eqref{eq:sign}.

\begin{corollary}\label{cor:plateau}
The raw upper curves are convex, nondecreasing and $s$-Lipschitz.
Suppose $\Delta=i_0-b_0^\sigma>0$ and let
$a_*=\max\{\alpha:i_\alpha=i_0\}$. Then $a_*>0$ and
\[
 (1-\alpha/a_*)\Delta\le i_\alpha-b_\alpha^\sigma\le\Delta
 \qquad(0\le\alpha\le a_*).
\]
The difference vanishes for $\alpha\ge a_*$. For a symmetric
law the liminf of the normalized log difference between the
independent and branching sums is zero at each order.
\end{corollary}

\begin{proof}
The finite normalized log maxima are suprema of affine functions of
slope in $[0,s]$. Taking upper limits preserves these properties by
the convexity inequality. All curves end at $s$. Continuity and
\eqref{eq:orientation} force $a_*>0$ and
$b_{a_*}^\sigma=i_0$, using the endpoint if $a_*=1$.
Take the chord on $[0,a_*]$ and use monotonicity. Under symmetry,
take a sequence attaining the branching upper rate and squeeze the
independent one by \eqref{eq:order} and finite-length domination.
\end{proof}

\subsection{What is needed at a fixed length}
A version in terms of families of words clarifies the difference
between a rate identity and finite-length recovery. For a nonempty
$E\subset S^{\times n}$ of words before multiplication,
let $E_j$ consist of its distinct suffix words of length $j$. Put
\[
 L_j(E)=\max_x \rho^j P\{w\in E_j,\ [w]=x\},
 \quad L_\B(E)=\max_{0\le j\le n}L_j(E),\quad
 L_\I(E)=\max(1,L_n(E)).
\]
The probability in $L_j$ uses a fresh $j$-letter word. Write
$R_X=\max_E \rho^nP(E)/L_X(E)^{1-\alpha}$. Then
\begin{equation}\label{eq:family}
 R_X\le A_n^X(\alpha)\le(1+ns)R_X.
\end{equation}
Indeed $\ind_E/L_X(E)$ is feasible at $r=1/L_X(E)$.
Conversely for the optimal branching weight $W_n$ above,
$E=\{W_n\ge z\}$ has $L_\B(E)\le1/z$ since every suffix weight
is at least $z$ there. For $\I$ the same statement uses its
optimal endpoint weight and $L_\I$. For $0<z\le r$ it follows that
$r^{-\alpha}\rho^nP(E)\le\min(r^{-\alpha}\rho^n,R_X/z)$,
also for an empty level set. Integrate in $z$ up to $r$ and use
$R_X\ge1$ from the full family. This gives \eqref{eq:family}.
In the inverse orientation one tests distinct prefix words in the
original coordinates.

\section{Copying intervals over the line}\label{sec:line}

Write $F\wr\Z=(\bigoplus_\Z F)\rtimes\Z$, with multiplication
$(f,x)(g,y)=(f\,g(\cdot-x),x+y)$. The base coordinate is the
height. Lamps are multiplied on the right in visit order. A direct
concatenation of two paths can write on the same lamps twice. We
instead expand each of a collection of spatial intervals into a row
of copies and prescribe the order in which a path visits them.
Coarse records of base paths also occur in the boundary analysis
of Frisch and Silva \cite[\S\S3.4 and 3.6]{FS}. What we need here
is recovery of the \emph{suffix} configurations at many cuts in one
long word.

\subsection{Records and observations}
Assume first that both signs of displacement occur. Group the lamps
in cells of $d$ consecutive sites for the gcd $d$ of the displacements,
and divide heights by $d$. This embeds the subgroup with shifts in
$d\Z$ into $F^d\wr\Z$, whose lamp group still has subexponential
growth by the product ball bound. The new displacements generate
$\Z$ as a semigroup. Indeed for any nonzero displacement $a$ choose
one $b$ of opposite sign and positive integers $u,v$ with $ua+vb=0$.
Then $-a=(u-1)a+vb$, and B\'ezout's identity applies.

Fix a bound $R\ge1$ on jump sizes and on the distances of all
writes from the departure height. For each displacement in $[-R,R]$
fix a word realizing it. These connecting words can have nontrivial
lamp products. Choose a fixed margin $H>2R+2$ large enough that all
their writes, when begun within $R$ of a boundary, are within
distance $H-1$ of that boundary.

For large $n$, let $w=\lceil n^{1/3}\rceil>2H+2$ and partition time
into $w$ consecutive blocks of nearly equal lengths at most
$T=\lceil n/w\rceil$. Partition heights into half-open intervals
$[a,a+w)$ with a common integer offset modulo $w$. On each path
choose the first offset giving at most $Rn/w$ changes of interval.
This exists by averaging, since a jump of size $l$ changes interval
for $|l|$ offsets. A jump cannot skip an interval.
In each time block group successive steps into maximal runs whose
\emph{departures} lie in one interval. There are at most
$w+\lceil Rn/w\rceil$ runs. Record the offset, the block, length,
starting and ending height of each run, and the two extreme heights
of each block including its endpoints. Each entry has $O(n+1)$
possibilities. The number $D_n$ of records satisfies
\begin{equation}\label{eq:record}
 \log D_n=O(n^{2/3}\log(n+2)).
\end{equation}

Fix a record. Declare exceptional every interval containing a
starting, ending, minimum or maximum height of any time block.
Delete all slots departing in these intervals. The number $d_0$
of deleted slots may be as large as $n$. In every other interval
observe its interior after omitting $H$ sites at each end. Only
steps departing in that interval can affect this interior.
In the possible write range $[-Rn-R,Rn+R]$ the number of unobserved
sites is at most
$B=4w^2+O_H(1+Rn/w)=O(n^{2/3})$.

At each time block boundary $j$ the height is fixed on the record.
Let $O_j$ be the observed part of the suffix lamp configuration,
placed at the original absolute coordinates using that height.
On the record it is a function of the retained suffix slots alone,
computed by placing each run at its recorded starting height.
The suffix displacement is fixed. Given $O_j$ the number of possible
relative suffix products is bounded uniformly by $Q_n=e^{o(n)}$.
For finite lamps take $Q_n=|F|^B$ in the current cell coordinates.
In general the sum of word lengths of all omitted lamp values is
at most $C_0 n$, with integer $C_0$ bounding the cost per increment.
If lamp ball volume is at most $C_\epsilon e^{\epsilon l}$ at
radius $l$, the number of possibilities is at most
\[
 \binom{C_0 n+B}{B} C_\epsilon^B e^{\epsilon C_0n}.
\]
This counts allocations of the length budget to the missing sites.
The logarithm of the binomial factor is $o(n)$, and $\epsilon>0$
is arbitrary.

\subsection{The itinerary}
Collapse each exceptional interval to a point. For a retained run
in $[a,a+w)$ with recorded start $x$ and finish $y$, the entering
and exiting sides are known. Its start is within $R$ of the
entering boundary and its finish within $R$ of the exiting boundary.
Indeed the block starts and ends in exceptional intervals. With
new left boundary $a'$, use the fixed words to go from the entrance
to $a'+x-a$, execute the run, then go from $a'+y-a$ to the exit.
The connectors affect only the margins. The total number of connector
letters per copy is $c_0\le C'_n=O(n^{2/3})$. Adjoining boundaries
match because no interval was skipped. A jump crossing a boundary
belongs only to the departing run.

Within a time block an adjusted run either goes through its interval
or forms a loop at one side. Every retained interval used in this
block lies strictly between the intervals of the two extreme heights.
A portion of path between the extremes must therefore cross it from
one side to the other on some visit. Between successive visits the
next entrance side is the preceding exit side, since the two sides
are separated by the interval. Attach the loops before the first
through passage to its beginning, and all later loops to the end of
the preceding through passage on this interval. Preserve their local
order. Moving loops this way leaves the itinerary connected and
preserves the full list of runs in each interval. Indeed removing
a loop leaves both incident pieces at the same boundary point.
Its new attachment is on that side, with no intervening through
passage on the interval. Only the order of runs on different
intervals can change.

Replace every retained interval by $k$ adjacent copies. Execute a
right-going passage with its attached loops in copies $1,\ldots,k$,
and a left-going passage in copies $k,\ldots,1$. The letters inside
each copy stay in their original order on that interval. This rule
applies separately in each block, whose endpoints are collapsed
points. Thus the arrangement is a fixed permutation of the retained
slots of $k$ words, with fixed connectors inserted. Runs may spill
into adjacent margins but never write on a different observed
interior.

Place the collapsed starting point at zero. Let $b_j$ be the
position at the expanded boundary for time $j$, and let $a'$ be
the left end of the row replacing $[a,a+w)$. These are determined
by the record and $k$. In copy $l$ a run with original start $x$
starts at $a'+(l-1)w+x-a$, including on left-going passages.
If $(f,z)$ is the relative suffix product, then for $H\le t<w-H$,
\[
 O_j^{(l)}(a+t)=f\big(a'+(l-1)w+t-b_j\big).
\]
Indeed the factors written there are exactly those of the
original suffix in copy $l$, in order, even for noncommuting
lamps. A common translation of the itinerary cancels in the
coordinate difference. The readout needs no knowledge of the
lamp values at the cut.

For completeness the same construction needs no generation assumption
in the one-sided case. Reflect spatial indices and heights if necessary
so all displacements are nonnegative. Use the same records, with
$H>2R+2$. Each retained interval used has just one run, in a single
block, entering from the left and exiting on the right. Replace
its width by the actual displacement $y-x$ of that run, placing
the run's start at the new left boundary and its end at the right.
Copy this segment $k$ times consecutively, with no connectors.
The original observed sites translate to distances greater than $R$
from both ends since $a\le x\le a+R$ and $y\ge a+w$.
Run writes are within $R$ of the segment or inside it, so the same
readout works. Unused intervals require no slots. With only zero
displacements the retained itinerary is empty and there is only the
omitted-site cost.

\subsection{The cost at every cut}
Let $\mathcal J_\B$ consist of all block boundaries including $0,n$,
and $\mathcal J_\I=\{0,n\}$. We state the estimate for a joint
weight, which will also yield an entropy formula. On $k$ words with
ordinary law $P^{\otimes k}$ take a weight $0\le W\le r'$,
$0<r'\le1$, supported on tuples in one fixed record.
Suppose that for the vectors of
prefixes $\boldsymbol u$ at time $j$ and targets $\boldsymbol x$,
\begin{equation}\label{eq:joint}
 \E[W\ind_{\{\boldsymbol Y_n=\boldsymbol x\}}\mid\boldsymbol u]
 \le \rho^{-k(n-j)}\qquad(j\in\mathcal J_X).
\end{equation}
Here and below $X=\B$ or $\I$. Integrate all deleted slots under
their original product distribution to obtain $\bar W$. For a fixed
vector of retained prefixes and any prescribed observation vector,
\begin{equation}\label{eq:obs}
 \E[\bar W\ind_{\{\boldsymbol O_j=\boldsymbol y\}}\mid
            \text{retained prefixes}]
       \le Q_n^k\rho^{-k(n-j)} .
\end{equation}
To see this, fix the deleted prefixes too. Sum \eqref{eq:joint}
over the at most $Q_n^k$ full targets obtained by multiplying
the possible relative suffixes on the left by the prefix products.
Then average over the deleted prefixes. On positive weight the
observation uses only retained suffix slots, so integrating out
deleted suffix slots gives exactly \eqref{eq:obs}. We may extend
the observation to arbitrary retained slots by placing the runs
at the recorded heights, even if inconsistent. An incompatible
retained tuple has $\bar W=0$. All averages use the original
letter probabilities, without conditioning on the record.

Prepend $kd_0$ free letters to the expanded itinerary so its total
length is $k(n+c_0)$. On this word use $\bar W$ in the permuted slots
times the indicator of all prescribed connectors, ignoring the free
letters. Call this weight $U$. At the boundary corresponding to $j$,
the fixed prefix exposes the retained prefixes in all copies.
For its product $g$ and full target $x$, the remaining product is
$g^{-1}x$. The readout therefore prescribes the observations, even
with the arbitrary initial translation. Values off the record are
irrelevant because positive $\bar W$ admits a compatible completion.
If $d_j$ deleted slots and $c_j$ connector letters per copy remain,
\eqref{eq:obs} bounds the scaled conditional expectation by
\begin{equation}\label{eq:deleted}
 \rho^{k(n-j-d_j+c_j)} Q_n^k\rho^{-k(n-j)}
       =(Q_n\rho^{c_j-d_j})^k .
\end{equation}
Future connector probabilities have been bounded by one.
At depth $h\le kd_0$ in the free part, condition up to its end
with the target fixed. The bound is
$\rho^{kd_0-h}(Q_n\rho^{c_0-d_0})^k=Q_n^k\rho^{kc_0-h}$,
even when $d_0$ is linear in $n$.
Inside a block in $\B$, condition forward to the next boundary,
holding the full target fixed. The intervening original slots number
at most $kT$, and the intervening and subsequent connectors together
number at most $kc_0$. Thus $U/(Q_n\rho^{T+c_0})^k$ is feasible at
scale $r'$ in either model. This is one divisor for all constraints.
With $p_*=\min_S\mu$, $\E_P U\ge p_*^{kc_0}\E W$. Consequently
\begin{equation}\label{eq:jointrep}
 m_{k(n+c_0)}^X(r')\ \ge\
 \rho^{kn}\E W\,e^{-kE'_n},\qquad
 E'_n=\log Q_n+sT+C'_n\log(1/p_*)=o(n).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:line}]
At length $n$ restrict a maximizing weight from Lemma~\ref{lem:cap}
to a record retaining at least $1/D_n$ of its mass. Use the product
of $k$ such weights in \eqref{eq:joint} under the original product
measure. With $E_n=E'_n+\log D_n$,
\begin{equation}\label{eq:rep}
 \log m_{k(n+c_0)}^X(r^k;s)
 \ge k(\log m_n^X(r;s)-E_n).
\end{equation}
For finite lamps $E_n=O(n^{2/3}\log(n+2))$ is a one-sided
replication cost.

In fact $G_n^X(s,y)=n^{-1}\log m_n^X(e^{-ny};s)$ converges for
every $s,y\ge0$. Fix $n$ and its record at $r=e^{-ny}$. For
arbitrary large $m$ take $k=\lfloor m/(n+c_0)\rfloor$. Monotonicity
in time and thinning the scale at log cost $y(m-kn)$ give
\[
 \liminf_{m\to\infty}G_m^X(s,y)\ge
 \frac{\log m_n^X(e^{-ny};s)-E_n-yc_0}{n+c_0}.
\]
Take $n$ along a limsup, using $c_0=o(n)$. The functions are
$1$-Lipschitz separately in $y,s$ by scaling and induction in
\eqref{eq:rec}, so convergence is locally uniform by finite nets.
Now
\[
 n^{-1}\log A_n^X(\alpha;s)
  =\max_{0\le y\le s}\{\alpha y+G_n^X(s,y)\}.
\]
This proves uniform convergence in $\alpha$ for each law including
the inverse. Apply Theorem~\ref{th:transfer}.
\end{proof}

\subsection{An entropy formula on one record}
Let $V_j$ denote the prefix \emph{word} and $P_j$ its product
measure on letters. For a probability $Q$ on words of a single
record set
\[
 f_j(Q)=js-\KL(Q_{V_j}\Vert P_j)+H_Q(Y_n\mid V_j).
\]
Here $H$ is Shannon entropy and $\KL(Q\Vert P)=\sum Q\log(Q/P)$
on positive mass. In particular $f_0=H_Q(Y_n)$ and
$f_n=ns-\KL(Q\Vert P_n)$. For each $X$ let $a_X(\alpha)$ be its
limit from Theorem~\ref{th:line}. Then
\begin{equation}\label{eq:VE}
 a_X(\alpha)=\lim_{n\to\infty}\frac1n
 \max_{\text{record}}\max_{Q\text{ on that record}}
 \left\{\alpha f_n(Q)+(1-\alpha)\min_{j\in\mathcal J_X} f_j(Q)\right\}.
\end{equation}
Only the allowed cuts distinguish the two optimizations.

Indeed let $r$ maximize $A_n^X$, restrict its weight to one record
as above, and normalize $Q=WP_n/\E_P W$, $m'=\rho^n\E_P W$.
The caps give $Q(V_j=u,Y_n=x)\le P_j(u)\rho^j/m'$, with an extra
factor $r$ at $n$. Taking log ratios to $P_j(u)$ and averaging gives
$f_j\ge\log m'$ and $f_n\ge\log m'-\log r$. The maximum in
\eqref{eq:VE} is therefore at least $\log A_n^X-\log D_n$.

Conversely fix $Q,n$, put $f=\min_{j\in\mathcal J_X}f_j(Q)$ and
$y=f_n(Q)-f$. Under $Q^{\otimes k}$ restrict to the event that
at every required $j$ the sum over the $k$ copies of
$\log(Q(V_j=u,Y_n=x)/P_j(u))$ is at most $k(js-f_j+\epsilon)$.
Its probability tends to one by the law of large numbers, the mean
per copy being $js-f_j$. On that event take weight
\[
 W=e^{k(f-ns-\epsilon)}
        \prod_{l=1}^k Q(w_l)/P_n(w_l)
\]
and zero elsewhere. The test at $n$ gives $W\le e^{-ky}$.
For a fixed vector of prefixes and targets, the test at $j$ is
constant on that cylinder. Integrating the density there bounds
the left side of \eqref{eq:joint} by
$\rho^{-k(n-j)} e^{k(f-f_j)}$. Thus \eqref{eq:jointrep} and
$k\to\infty$ give $(n+c_0)a_X(\alpha)\ge f+\alpha y-\epsilon-E'_n$.
In particular, if $M_n$ denotes the unnormalized maximum in
\eqref{eq:VE}, letting $\epsilon\downarrow0$ gives
\[
 \log A_n^X(\alpha)-\log D_n\le M_n
 \le (n+C'_n)a_X(\alpha)+E'_n .
\]
Divide by $n$ and use Theorem~\ref{th:line} to obtain \eqref{eq:VE}.

Allowing arbitrary mixtures of records before taking the minimum
would already change the independent answer at zero in
Theorem~\ref{th:gaps}. Indeed the unrestricted maximum of
$\min(f_0,f_n)$ is $\min_{0\le q\le1}(qns+\ps_n(q))$.
For a fixed endpoint law, ordinary conditional bridges minimize
relative entropy by the chain rule. Maximizing $(1-q)f_0+q f_n$
then gives $qns+\ps_n(q)$ at endpoint law proportional to $p_n^q$
by nonnegativity of relative entropy. At a minimizing $q$ its
derivative $f_n-f_0$ vanishes in the interior, is nonnegative at
zero or nonpositive at one. Thus that law realizes the smaller
coordinate at the stated value. This explains the order of the
operations in \eqref{eq:VE}.

\section{An ordered lamp walk}\label{sec:lamp}

Let $N\ge2$ be an integer, $V=\Z/N^2\Z$, and
\[
 F=(V\times V)\rtimes\langle\sw\rangle,\qquad
 \sw^2=e,\qquad \sw(x,y)\sw=(y,x),\qquad
 H=V\times\{0\},\quad K=NV\times\{0\}.
\]
In $F\wr\Z$ index the lamp of edge $[j,j+1]$ by $j$.
A step crosses one edge and multiplies its lamp on the right by a
fresh uniform element of $H$ for $\Rstep$ and $\sw K$ for $\Lstep$.
Thus the increment writes at relative site $0$ or $-1$, respectively.
For $0<c\le1$ put
\begin{equation}\label{eq:law}
\begin{gathered}
 \gamma=\frac{1+c}{2},\qquad
 w_R=N^{2-\gamma},\qquad w_L=N^{1+\gamma},\\
 \rho=w_R+w_L,\qquad
 P(\Rstep)=w_R/\rho,\qquad P(\Lstep)=w_L/\rho .
\end{gathered}
\end{equation}
Use deterministic offspring when $\rho$ is integral, and otherwise
a mixture of the two neighboring integers with this mean.
For $c=1$ the scaled masses are $N,N^2$ and $\rho=N(N+1)$.

The pure right translation belongs to the support. Composing it
with a left swap in the two possible orders gives isolated swaps
at $0$ and $-1$. The latter followed by a left swap gives pure left
translation. A decorated right step and pure left translation give
$H$ at zero. Conjugation by the swap and translations now generate
all lamps. This proves semigroup generation.

\subsection{Where chronology enters}
Moving the swaps in a local product to the right routes each
independent subgroup variable to one of two coordinates. A sum of
independent uniform variables in the nested subgroups $NV,V$ is
uniform on the largest one present. The two coordinates use disjoint
variables. Given a direction word the endpoint is therefore uniform
on its support. For a single edge we obtain the following exponents.
\[
\begin{array}{c|rrrrrrr}
 \text{crossings in order} & R&L&RL&LR&RLR&LRL&RLRL\\ \hline
 \log_N|\text{support}| &2&1&3&2&4&3&4
\end{array}
\]
In particular $|H\sw K|=N^3$, whereas $\sw K H=\sw H$ has
size $N^2$. An arbitrary list on one edge has at most $N^4$
outcomes because its swap parity is fixed. Conditional alternating
lamp words also occur in Brieussel and Zheng \cite[\S3]{BZ}.
Here the coset makes the two orders store different amounts of
information.

Write $D=\log N$. All rates exist by Theorem~\ref{th:line}.
For a direction word let $a$ count right steps, $l=n-a$ left steps,
$M$ be its maximum height including zero, and $d=a-M$. Exactly $M$
right steps set records. Each other right step pairs with the
immediately preceding crossing of its own edge, which was leftward.
The pairs are disjoint. Each $LR$ pair loses one power of $N$
relative to unmerged labels. Hence the total support size and
the total scaled probability of the word are bounded respectively by
\begin{equation}\label{eq:two}
 N^{2a+l-d}=N^{n+M},\qquad
 w_R^aw_L^l=N^{n+\gamma n-ca}.
\end{equation}

Cut at the first visit to $M$. If $j$ left steps precede that
visit, $j\le d$ and the prefix length is $k=M+2j$.
The suffix has maximum zero relative to its start, so its support
is bounded by $N^{n-k}$. By \eqref{eq:cut} the branching contribution
is at most
\begin{equation}\label{eq:three}
 N^{(2-\gamma)M+3j+n-k}
     =N^{n+(1-\gamma)M+j}\le N^{n+a-\gamma M}.
\end{equation}
For $c=1$ the three bounds at occupancy reduce to
$N^{n+\min(M,l,d)}\le N^{4n/3}$. They cover every interleaving.
In contrast $R^k L^k$ at length $2k$ has independent mass $N^{3k}$
on $N^{3k}$ sites. At the turn the expected number of particles
following $R^k$ is $N^{(2-\gamma)k}$, just $N^k$ at $c=1$.
Each has $N^k$ possible remaining displacements.
Under reversal and inversion every suffix corresponds to an
original prefix $R^u L^v$, $v\le u$. Its support exponent exceeds
its scaled mass exponent by $\gamma(u-v)$. The reversed excursion
therefore satisfies every cap as an indicator, also for general $c$.

\begin{proposition}\label{prop:leading}
For $0\le\alpha\le1$ the independent and forward branching rates
belong to $[Df_X,Df_X+\log 2]$ for their respective coefficients
\[
 f_\I=1+\max\{1/2,\alpha\gamma\},\qquad
 f_\B=1+\max\{1/(2+c),\alpha\gamma\}.
\]
When $c=1$, $N\ge 46$ and $0\le\alpha\le1/5$,
\begin{equation}\label{eq:betterB}
 b_\alpha^+\le \tfrac43D+\tfrac13\log2+\log(3/2).
\end{equation}
\end{proposition}

\begin{proof}
Put $x=a/n$. The support and prefix bounds together limit the
branching exponent above $n$ to $\min(M,a-\gamma M)\le a/(1+\gamma)$.
Thus use $v=1/(1+\gamma)$ in branching and $v=1$ in independence.
At $r=N^{-ny}$ the contribution to $r^{-\alpha}m_n(r)$ has
base-$N$ exponent per step at most
\[
 1+\min(vx,\gamma-cx-y)+\alpha y .
\]
Maximizing over $y\ge0$ replaces the last two terms by
$\alpha(\gamma-cx)+(1-\alpha)\min(vx,\gamma-cx)$.
The maximum over $x$ occurs at zero or $x=\gamma/(v+c)$, giving
the coefficients claimed. Summing over words costs at most $\log 2$
per step.

For the common lower term take weight $N^{-n\gamma}$ on $L^n$
at that scale. Each suffix of length $j$ has scaled mass per site
$N^{j\gamma}$ before discounting. The balanced excursion gives
the other independent term. For branching take the indicator of
$L^j R^{j+M}$, $j=\lfloor\gamma M\rfloor$. Right-only suffixes
meet every cap. A suffix with $u\le j$ left steps has support
exponent $2(j+M)$ and scaled mass exponent at most
$3j+(2-\gamma)M\le2(j+M)$. Thus the whole indicator is feasible.
Divide the latter mass exponent at $u=j$ by $2j+M$ and let
$M\to\infty$.

For the refinement with $c=1$, the optimized exponent above $n$
for a word with $l$ left steps is at most
\[
 \min\{l,\alpha l+(1-\alpha)(n-l)/2\}
 \le n/3-(\log_N 2)(l-n/3).
\]
The two lines meet at $n/3$ and the second has slope at most $-1/5$,
while $\log_N2\le1/5$. Sum the resulting factor $2^{-l}$ over all
words to get $(3/2)^n$ and \eqref{eq:betterB}.
\end{proof}

In particular at $c=1$, $N=4096$ the gap from $3D/2$ in
\eqref{eq:betterB} is
\begin{equation}\label{eq:numerical}
 D/6-\log(3/2)-(\log2)/3>0.74978.
\end{equation}
For example this follows by summing the first ten terms of
$\log v=2\sum_{j\ge0} z^{2j+1}/(2j+1)$,
$z=(v-1)/(v+1)$, at $v=2,3/2$ and bounding each tail by
$2z^{21}/(21(1-z^2))$. By \eqref{eq:orientation}, whenever
$b_\alpha^+<i_\alpha$ we have $i_\alpha=i_0=b_\alpha^-$.
It thus suffices to compare pressure to the independent
\emph{occupancy} rate.

\section{Separating independent growth from pressure}\label{sec:count}

In this section $c$ is fixed and
\[
 t_0=\frac{c}{1+c},\qquad \theta=\frac{1}{1+c},\qquad
 x=N^{-t_0},\qquad y=2^\theta x^2.
\]
The following asymptotics take the time limit first.
\begin{proposition}\label{prop:asym}
For the walk \eqref{eq:law}, as $N\to\infty$,
\[
 \calP_0(s)=\tfrac32D+x+O_c(x^2),\qquad
 i_0=b_0^-=\tfrac32D+\tfrac12 y+O_c(x^3).
\]
For $c=1$ and $N=4096$ one has
$\calP_0(s)-i_0>0.01482$.
\end{proposition}

\subsection{Disjoint strings for the pressure lower bound}
Write $J(t)=(1-t)s+\Lambda(t)$. For a class of paths with
scaled mass $A$ and uniform law on $B$ sites its contribution in
isolation to the power sum at $q=1-t$ of the scaled law is
$A^{1-t}B^t$. Without uniformity this is an upper bound by concavity.
At $t=t_0$ the two bounds in \eqref{eq:two} give a contribution
at most $N^{3n/2}x^d$ per word. For fixed time of first maximum,
the exceptions to $R$ before the turn and $L$ afterwards number
exactly $d$. Hence the sum of the bounds is at most
$(n+1)N^{3n/2}(1+x)^n$. Subadditivity of the power yields
$J(t_0)\le3D/2+\log(1+x)$.

For a lower bound concatenate arbitrary packets $R$ or $RLR$
in one family, and $L$ or $LRL$ in another. Each advances one
edge into fresh space. Within either family the displacement
gives the number of packets, and the parity on each edge identifies
the packet. The supports within a family are disjoint.
After dividing out $N^{3/2}$ per letter, the weights for single
and triple packets, by the local products in Section~\ref{sec:lamp},
are
\[
\begin{array}{c|cc}
 & A_1 & A_3\\ \hline
 \text{right} &N^{\gamma(t-t_0)}&xN^{-(1-\gamma)(t-t_0)}\\
 \text{left}  &N^{-\gamma(t-t_0)}&xN^{-(1+\gamma)(t-t_0)} .
\end{array}
\]
For fixed $t$ the weight sum $C_n$ over packets of total length $n$
obeys $C_n=A_1C_{n-1}+A_3C_{n-3}$, $C_0=1$, $C_j=0$ for $j<0$.
Its exponential base is the positive root $v$ of
$A_1/v+A_3/v^3=1$, since $C_n/v^n$ is bounded between positive
constants by convex averaging from the first three values.

Let $u>1$ solve $u^{-1}+xu^{-3}=1$. For $t\le t_0$ the left
family gives $A_1/u+A_3/u^3\ge1$. For $t\ge t_0$ the right
family gives the same inequality, since this convex function of
$t$ has value one at $t_0$ and derivative there
$D(\gamma/u-(1-\gamma)x/u^3)>0$. Each family gives a submeasure
of the walk. Consequently
\begin{equation}\label{eq:presspack}
 \tfrac32D+\log u\le\calP_0(s)\le\tfrac32D+\log(1+x).
\end{equation}
Since $u=1+x/u^2$, this proves the pressure expansion.

\subsection{Grouping paths before clipping}
Let $z=2a-n=2h$ be the final height. Compare a path to the
monotone route from $0$ to its maximum $M$ and back to $z$.
Each edge $e$ has $d_e\ge0$ extra crossings \emph{in each
direction}, by net flux and the visit to $M$. Their sum $\sum_e d_e$
is $d=a-M$. The edges
\[
 \mathcal C=[\max(0,z),M)\cap\Z
\]
have baseline list $RL$ and will be called the core. Let
$p=\sum_{e\in\mathcal C}d_e$, $q=d-p$ in this counting argument.
For fixed $M,z,(d_e)$ let $T$ be the number of direction words.
Each edge has a prescribed alternating list, with the initial
direction determined by its side of the origin. Hence all $T$
words have identical conditional endpoint law.

A core edge with $d_e>0$ loses at least $3+3d_e-4\ge2d_e$
support exponents by the fixed parity bound. Elsewhere the $LR$
pairing loses at least $d_e$, since every extra right crossing
has a preceding left crossing on that edge. The unmerged support exponent is
$2a+n-a=3n/2+h$, and the scaled mass exponent of one word is
$3n/2-ch$. Thus, after division by $N^{3n/2}$, the contribution of
a group of such paths to $I_n$ is bounded by
\begin{align}
 \min\{T N^{-ch},N^{h-2p-q}\}
 &=T^\theta x^{2p+q}
 N^{-c(h-h_*)_+-(h_*-h)_+},\label{eq:profile}\\
 h_*&=\theta(2p+q+\log_N T).\nonumber
\end{align}
Summing these bounds is legitimate even across overlapping supports.
Grouping before clipping is essential to the exponent $\theta$ of
the multiplicity.

Lists of departures at the vertices determine the entire path.
At a vertex other than $z$ the last departure, if any, points
towards $z$, since otherwise the path must return. At height $v$
there are $m=d_{v-1}+d_v$ extra departures. After removing the
forced last departure when applicable, the list has at most $m+1$
entries with prescribed counts.
Indeed there are at most two baseline departures, and at most
one at $z$. Every binomial coefficient in row $m+1$ is at most
$2^m$ by Pascal's identity. Summing $m$ over vertices counts
$2(p+q)$ extra departures.

Call a core edge isolated if $d_e=1$ and both neighbors are in the
core with count zero. At its two endpoints the last departure is
leftward. The left endpoint has two right departures and one left,
and the right endpoint has one right and two left. This gives at
most $1\cdot2$ lists instead of four. The vertex pairs of isolated
edges are disjoint. If there are $k$ such edges, we obtain
\begin{equation}\label{eq:Tcount}
 T\le\widehat T=2^k4^{p-k+q}.
\end{equation}

Replace $T$ by $\widehat T$ everywhere in \eqref{eq:profile} by
monotonicity of the minimum. Denote the resulting center by
$\widehat h_*$ and let $v=|h-\widehat h_*|$. The displacement obeys
\[
 |z|\le L(p+q)+2v,\qquad L=2\theta(2+\log_N4).
\]
Here $L$ is a numerical bound, unrelated to word information.
Outside the core there are $|z|$ baseline edges and at most $q$
additional positions below $\min(0,z)$. At fixed $M,z$, core
counts and $q$, both $\widehat T$ and $v$ are independent of the
outside allocation. Its number of choices is at most
\[
 \binom{|z|+2q}{q}\le(1+w)^{|z|+2q}w^{-q}\qquad(w>0).
\]
This overcounts weak compositions and includes the empty choice.

Choose $w$ such that
\begin{equation}\label{eq:geom}
 (1+w)^2 N^{-c}\le1,\qquad
 \frac{4^\theta x(1+w)^{L+2}}{w}<1,\qquad
 B=4^\theta x^2(1+w)^L<1/2 .
\end{equation}
Since $c\le1$, the first condition absorbs the factor $(1+w)^{2v}$
using the final power of $N$ in \eqref{eq:profile}. The second
sums the outside totals geometrically, leaving up to a constant
the weight $A^kB^{p-k}$, where $A=2^\theta x^2(1+w)^L$.

Partition the occupied core edges ($d_e>0$) into maximal runs of
consecutive edges. At an interior start a run of total count one
costs $A$. Runs of total count $m\ge2$ have at most $2^{m-1}$
compositions, each of weight $B^m$. At each of the at most two
boundary starts allow a singleton of weight $B$ instead. Dropping
all compatibility requirements on sets of starts increases the
upper bound. There are at most $n/2$ core positions, and polynomially
many choices of $M,z$. Hence
\begin{equation}\label{eq:coreupper}
 i_0-\tfrac32D\le
 \tfrac12\log\left(1+A+\frac{2B^2}{1-2B}\right).
\end{equation}
With $w=16x$, \eqref{eq:geom} holds for all large $N$ at fixed
$c$, and \eqref{eq:coreupper} gives $y/2+O_c(x^3)$.

At $N=4096$, $c=1$, take $w=4x=1/16$ and increase $L$ to $3$.
In \eqref{eq:geom} the middle ratio is $(17/16)^5/2<1$.
We have $A<0.000415$ and $B<0.000586$ using $\sqrt2<1.415$.
Thus \eqref{eq:coreupper} is less than $0.000208$. In
\eqref{eq:presspack}, with $v_0=x/(1+x)^2=64/4225$,
\[
 \log u\ge\log(1+v_0)\ge v_0-v_0^2/2>0.015033 .
\]
The stated finite pressure gap follows.

\subsection{A matching construction with all reflected caps}
Take $m$ consecutive core edges and mark $p$ among the first $m-1$.
Put $\beta=\log_N2$ and choose
\begin{equation}\label{eq:plus}
 z=\lceil 2\theta(2+\beta)p\rceil,\quad h=z/2,\quad
 0\le h-\theta(2+\beta)p<1/2,\quad n=z+2m+2p.
\end{equation}
Start with $z$ right steps and traverse the core outward and back.
At each mark choose either $RLR$ outward and $L$ back, or $R$
outward and $LRL$ back. Unmarked edges have just $RL$.
Reserving the last edge ensures that the first hit of $z+m$
separates the two passes. Counts on the outward pass then recover
the choices, giving $2^p$ different words per pattern. Each marked
edge has list $RLRL$ either way. Parity distinguishes different
marked sets, and the $2^p$ words for a given set have the same
uniform endpoint law.

The support exponent is $3n/2+h-2p$ and the aggregate scaled
mass exponent is $3n/2-ch+p\beta$. Thus already at the root the
cap requires
\[
 (1+c)h\ge (2+\beta)p .
\]
The plus sign in \eqref{eq:plus} pays for all the choices.

Reverse and invert the words and use the indicator of their union.
For a full inverse target $x$, the parities in $x^{-1}$ fix the
set of marks. For a reflected prefix of product $g$ the suffix
must have product $g^{-1}x$. Thus the corresponding original
prefix must have product $x^{-1}g$. For a prescribed
direction word its scaled mass at any relative site is bounded by
$N^{-S'}$, where $S'$ is the support exponent minus the mass
exponent of that original prefix, by conditional uniformity.
If the original prefix has length at most $z$, its directions
are prescribed, and the reflected prefix already fixes the rest of
the directions. There is at most one word and $S'\ge0$.
After the initial run the surplus is $\gamma z\ge(2+\beta)p$.
On the outward pass a mark costs at most $1-\gamma$ even at an
internal cut, since the local surpluses for $R,RL,RLR$ are
$\gamma,0,\gamma-1$. Unmarked outward steps contribute positively.
On return each edge follows a subsequence of the nonincreasing
list $\gamma,0,\gamma-1,-2$ for $R,RL,RLR,RLRL$.
Thus the surplus throughout the return is at least its final
value $(1+c)h-2p\ge\beta p$. In both passes this covers even
$2^p$ possible direction lists, since $2^p N^{-\beta p}=1$.
Their label probabilities were already included in $N^{-S'}$.
This verifies \eqref{eq:cap} at every prefix.

By \eqref{eq:plus}, $N^{-ch+p\beta}\ge N^{-c/2}y^p$.
Consequently, writing $B_n^-$ for inverse branching,
\[
 B_n^-\ge N^{3n/2-c/2}\binom{m-1}{p}y^p .
\]
Choose $p$ maximizing the displayed binomial weight. It is at
least $(1+y)^{m-1}/m$, and $p/m\to y/(1+y)$ by consecutive
ratios. For fixed $N$ let $m\to\infty$. Using the exact length in
\eqref{eq:plus} gives
\[
 b_0^--\tfrac32D\ge
 \frac{\log(1+y)}
 {2+\big(2+2\theta(2+\beta)\big)y/(1+y)}
 =y/2+O_c(y^2).
\]
Together with \eqref{eq:coreupper}, domination and the strict
forward gap for large $N$ this proves Proposition~\ref{prop:asym}.
The equality $b_0^-=i_0$ at fixed large $N$ uses
Theorem~\ref{th:orient}.

\subsection{Tuning the interval and locating the corner}
\begin{proof}[Proof of the gaps in Theorem~\ref{th:gaps}]
Choose $c=1/m$ for an integer $m\ge1$ such that
$\alpha_0<1/(1+c)$. Set $N=B^{2m}$ for a sufficiently large
integer $B$. Then the scaled masses in \eqref{eq:law} are the
integers $B^{3m-1},B^{3m+1}$. Proposition~\ref{prop:leading}
gives, uniformly on the stated interval,
\[
 b_\alpha^+\le
 D\left(1+\max\{1/(2+c),\alpha_0\gamma\}\right)+\log2
 <3D/2\le i_0 .
\]
Theorem~\ref{th:orient} now gives $i_\alpha=i_0=b_\alpha^-$ on
this interval and $i_\alpha=b_\alpha^-$ on $[0,1]$. By
Proposition~\ref{prop:asym}, $i_0<\calP_0(s)\le\calP_\alpha(s)$.
For the specified finite example combine \eqref{eq:numerical}
with the finite bound of Proposition~\ref{prop:asym}.
\end{proof}

\begin{proposition}\label{prop:corner}
For any finite step support and $0\le\alpha<1$, let $r_\alpha$ be
the lower or upper raw rate in either experiment, with either sign.
If $\delta=\calP_\alpha(s)-r_\alpha>0$, then
$J(t)=(1-t)s+\Lambda(t)$ has a unique minimizer $t_*$ on
$[0,1-\alpha]$. It is interior and
\begin{equation}\label{eq:slope}
 \Lambda'_-(t_*)\le s-\frac{\delta}{1-\alpha-t_*},
 \qquad
 \Lambda'_+(t_*)\ge s+\frac{\delta}{t_*}.
\end{equation}
\end{proposition}

\begin{proof}
We give a suffix version of the tilted trajectory argument of
\cite[\S\S4.3--4.4]{FKS}. Work in the chosen orientation.
At a differentiability point $0<t<1-\alpha$ of $\Lambda$ set
$q=1-t$, $v=\Lambda'(t)$. For a word of length $j$ let
$Q_j$ have density $e^{tL(w)-\ps_j(q)}$ relative to $P$.
Under $Q_j$ the variable $L(w)/j$ concentrates exponentially
near $v$. For example the upper tail at $v+\epsilon$
has upper exponent at most
$\Lambda(t+h)-\Lambda(t)-h(v+\epsilon)<0$ for small $h>0$.
Use $-h$ for the lower tail. By subadditivity of $L$, the
length-$j$ suffix marginal of $Q_n$ is dominated by
$\exp(\ps_{n-j}(q)+\ps_j(q)-\ps_n(q))Q_j$.
The exponent is $o(n)$ uniformly for $j\le n$, since
$\ps_l(q)=l\ps(q)+o(l)$. Hence with $Q_n$-probability tending
to one, the whole word has information at most $n(v+\epsilon)$
and every length-$j$ suffix has information at least $jv-n\epsilon$.
Indeed the latter is automatic for $j\le n\epsilon/C$, and a
union bound suffices for the longer suffixes.

Call this event $E$. At any prefix with $j$ letters remaining,
an admissible target requires a suffix product of probability
at most $e^{-jv+n\epsilon}$. Therefore $r\ind_E$ is feasible
at $r=\exp(-n((s-v)_++\epsilon))$, since
$r e^{j(s-v)+n\epsilon}\le1$. Undoing the tilt gives
$P(E)\ge Q_n(E)\exp(\ps_n(q)-nt(v+\epsilon))$.
Testing $r^{-\alpha}m_n^\B(r)$ and sending $\epsilon$ to zero yields
\[
 r_\alpha\ge\Lambda(t)+s-(1-\alpha)(s-v)_+-tv .
\]
Approach any minimizer by differentiability points on either available
side. Convexity gives the corresponding one-sided derivatives as
limits. At a left boundary minimizer the right slope of $\Lambda$
is at least $s$, and at a right boundary minimizer its left slope is
at most $s$. Either gives equality with pressure, a contradiction.
At an interior minimizer the left and right slopes straddle $s$.
Subtracting the two lower bounds from $J(t_*)$ gives
\eqref{eq:slope}. The strict inequalities about $s$ force uniqueness.
\end{proof}

Thus whenever the strict slope condition fails at all interior
points, both experiments converge to pressure. The order at which
pressure is recovered can in fact be identified from occupancy
and the ordinary walk.

\begin{corollary}[Extent of the pressure gap]\label{cor:extent}
For fixed growth and any finite step support, let $q_*$ be the
smallest minimizer of $qs+\ps(q)$ on $[0,1]$. Choose one experiment,
one orientation and either the lower rates or the upper rates
$r_\alpha$. Write $\delta_\alpha=\calP_\alpha(s)-r_\alpha$.
Then
\[
 \begin{aligned}
 (1-\alpha/q_*)\delta_0\le\delta_\alpha&\le\delta_0
      &&(0\le\alpha<q_*),\\
 \delta_\alpha&=0 &&(q_*\le\alpha\le1).
 \end{aligned}
\]
If $\delta_0>0$, the minimizer is unique and interior.
\end{corollary}

\begin{proof}
For $\alpha\ge q_*$ convexity makes $\alpha$ a minimizer on
$[\alpha,1]$. A boundary minimum rules out a gap by
Proposition~\ref{prop:corner}, with order one given by population.
In particular both lower and upper rates at $q_*$ equal
$\calP_0(s)$. For $\alpha<q_*$ the pressure minimum stays constant,
so monotonicity gives the upper bound on $\delta_\alpha$. Take
the chord between $0$ and $q_*$ of the convex function
$n^{-1}\log A_n^X(\cdot\,;s)$. For upper rates take a limsup in
the chord inequality. For lower rates first pass to a subsequence
realizing the lower rate at zero. Its upper limit at $\alpha$
still bounds the full lower rate from above. This proves the other
bound without assuming convexity of a liminf. The last assertion
is Proposition~\ref{prop:corner} at zero.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:gaps}]
Apply Corollary~\ref{cor:extent} to the independent gap at $\alpha_0$.
It gives $q_*>\alpha_0$ and proves the claims about pressure
recovery. In particular a single $t_*=1-q_*$ witnesses the strict
slope condition throughout the prescribed interval. The two
single-letter families $R^n,L^n$ give
$J(t)\ge 3D/2+\gamma D|t-t_0|$. Hence \eqref{eq:presspack} gives
\[
 |q_*-\theta|\le\frac{\log(1+x)}{\gamma D}.
\]
At $N=4096$, $c=1$, the right side is less than $0.00188$.
Let $a_*$ be the end of the independent occupancy plateau as in
Corollary~\ref{cor:plateau}. Strict loss in forward branching at
$\alpha_0$ implies $a_*>\alpha_0$, and $i_{q_*}=\calP_0(s)>i_0$
implies $a_*<q_*$. Thus the loss due to ancestry disappears
strictly before the independent pressure gap closes.
\end{proof}

The independent shortfall in Theorem~\ref{th:gaps} also excludes a speed-$n$
large deviation principle for $X=L(X_1\cdots X_n)/n$ with convex rate $I$.
Indeed on $[0,C]$ such a principle gives
$\Lambda(t)=\sup_x(tx-I(x))$ and $i_0=\sup_x(\min(s,x)-I(x))$
by the compact Laplace principle (bound on a finite cover of small
closed intervals and test open neighborhoods for the reverse bound).
At the interior minimizing $t_*$ for occupancy the maximizing $x$'s
in the first formula form a compact interval by convexity of $I$.
Its extremes are the one-sided derivatives, by testing current
maximizers at nearby parameters and taking limit points of nearby
maximizers. Thus $s$ belongs to that interval, giving
$i_0\ge s-I(s)=\calP_0(s)$, a contradiction.

\section{When the product set is large}\label{sec:finite}

We now prove Theorem~\ref{th:noloss}. Fix a length $n$ satisfying
\eqref{eq:join}, abbreviate $\ell=\ell_n$, $d=d_n$, $K=K_n$,
and keep $s$ fixed. Constants in this section depend only on
$\mu,s$. We first prove the uniform profile estimate
\begin{equation}\label{eq:finiteclip}
 \Phi_n(v)-O(K)\le \log m_n^\B(e^{v-ns};s)
 \le \log m_n^\I(e^{v-ns};s)\le\Phi_n(v),
 \quad \Phi_n(v)=\min_{0\le q\le1}\{qv+\ps_n(q)\}
\end{equation}
for $0\le v\le ns$. For $v<0$ the log totals are $v$ exactly.
At $a=v/n$ the scale comparison is
\begin{equation}\label{eq:sandwich}
 B_n(a)\le m_n^\B(e^{n(a-s)};s)\le I_n(a)
           =m_n^\I(e^{n(a-s)};s).
\end{equation}
For the lower bound multiply a feasible weight at $a$ by
$e^{n(a-s)}$. At a prefix of length $k$ the left side of
\eqref{eq:cap} changes by the factor $e^{-k(s-a)}\le1$, and
the total scaled mass is unchanged. The upper bound in
\eqref{eq:finiteclip} follows from $1\wedge z\le z^q$ for $z>0$.
It remains to control two losses at growth $a$.

Even without \eqref{eq:join}, the independent spectrum is determined
by just the two occupancy curves as growth varies. Indeed
\[
 i_\alpha(s)=\max_{0\le a\le s}
 \{\alpha(s-a)+\max_{\sigma=+,-} b_0^\sigma(a)\}.
\]
To see this use $m_n^\I(e^{n(a-s)};s)=I_n(a)$ in the definition
of $A_n^\I$. The functions $n^{-1}\log I_n(a)$ are $1$-Lipschitz,
so a finite mesh interchanges the maximum and the limsup.
Apply Theorem~\ref{th:orient} at each growth, taking all occupancy
rates at $a=0$ to be zero. The maximizing sign in that theorem is
chosen at fixed growth.

\subsection{Joining two classes of words}
For $i+j\le n$ take nonempty classes of words of lengths $i,j$,
with ordinary probabilities $U,V$. Bin the restricted probability
of each endpoint in the first class by its negative log in unit
intervals. There are $O(n+1)$ bins, since any positive mass is at
least $e^{-Cn}$. Keep a bin carrying the largest total mass.
Do likewise for the second class. If $E,F$ are the selected sets
of endpoints, apply \eqref{eq:join} and choose \emph{one}
representation $xgy$ of each distinct output, with
$x\in E,y\in F$ and a prescribed word for $g$ of length at most
$\ell$. Retain a common connector length by pigeonholing, losing
at most $\ell+1$, and pad on the right with one fixed word to
length $i+j+\ell$. Right cancellation preserves distinctness.

For each retained output take all pairs of words in the original
classes at its prescribed endpoints, with the chosen connector
and padding. Their union has ordinary probability at least
\begin{equation}\label{eq:joined}
 UV e^{-\kappa_n},\qquad
 \kappa_n=d+C\ell+\log(\ell+1)+2\log(Cn+2)+2=O(K).
\end{equation}
Indeed each selected endpoint on the first side carries at least
$U/(e(Cn+2)|E|)$, and likewise on the second side. Each prescribed
insertion costs at most $C\ell$ in log probability, including
padding. Crucially a target determines the chosen two products and
the positions and contents of all inserted letters.

There is also a power sum consequence, uniformly on $[0,1]$,
\begin{equation}\label{eq:add}
 0\le \ps_i(q)+\ps_j(q)-\ps_{i+j}(q)\le O(K)
                   \qquad(i+j\le n).
\end{equation}
Use unrestricted endpoint information bins, selecting by total
$q$-power this time. Each selected $x$ has
$p_i(x)^q\ge e^{\ps_i(q)-1}/((Cn+2)|E|)$, also at $q=0$,
and likewise for $y$. The same count of distinct outputs, and
the probability lower bound $p_i(x)p_j(y)e^{-C\ell}$ for each,
give $\ps_{i+j+\ell}(q)\ge\ps_i(q)+\ps_j(q)-\kappa_n$.
Subadditivity bounds the extra term by $\ell\log|S|$.
The output length may exceed $n$ here. The hypothesis is used
only for the two input sets.

\subsection{Removing the cost of ancestry}
We claim for all $0\le a\le s$ that
\begin{equation}\label{eq:BtoI}
 \log B_n(a)\ge\log I_n(a)-O(K).
\end{equation}
We may assume $\ell<n$, since otherwise the trivial bounds
$1\le B_n(a)\le I_n(a)\le e^{na}$ suffice. Put $m=n-\ell$ and
$F(w)=L(w)-a|w|$. Thus
\[
 I_m(a)=e^{am}\E_P e^{-(-F(w))_+}.
\]
Cut $w=uz$ where $F$ on prefixes is maximal, with ties settled
by the first occurrence. Group words by cut length and the integers
$H=\lfloor F(u)\rfloor$, $D=\lfloor(-F(w))_+\rfloor$.
Keep a class $\mathcal A$ carrying at least an inverse polynomial
fraction of this weighted sum. Project to the two classes of pieces.
The product of their ordinary probabilities is at least $P(\mathcal A)$,
since the cut length is now fixed and their Cartesian product
contains $\mathcal A$.

Join in the rotated order $z,u$ by \eqref{eq:joined}.
Every suffix of $u$ has $F\ge0$ by subadditivity and the maximal
cut, and $F(u)\ge H$. Each suffix of $z$ has
$F\ge-D-H-2$ by subtracting the maximal prefix bound from $F(w)$.
These statements hold separately for every member of each projected
class. Hence for any suffix of the joined word the sum of $F$ on
the remaining original pieces, ignoring inserted letters, is at
least $-D-2$, even after mixing the classes.

Given a prefix of length $k$ and the target, the displacement
needed to finish any partly read piece is fixed, as is each
subsequent piece product. Indeed the target has a single chosen
representation. If the product prescribed for one piece is $y$
and its exposed part has product $g$, the rest must give $g^{-1}y$.
Drop all restrictions except these product requirements. The
remaining original slots are disjoint, so the conditional probability
of the entire completion event is bounded by the product of the
ordinary probabilities of these displacements.
At least $m-k$ original letters remain, so the bound is
$e^{-a(m-k)+D+2}$. It remains valid inside connectors and padding.
The weight $e^{-a\ell-D-2}$ on the joined class now satisfies
\eqref{eq:cap} at growth $a$. Its total scaled mass is at least
$e^{am-D-2}P(\mathcal A)e^{-O(K)}\ge I_m(a)e^{-O(K)}$.

Finally one added letter satisfies
\begin{equation}\label{eq:adjacent}
 I_{j+1}(a)\le\max(e^a,|S|) I_j(a).
\end{equation}
Split by the last letter before clipping. From an old scaled mass
$z$ the sum is at most
$\sum_{g\in S}\min(1,e^a\mu(g)z)\le\min(|S|,e^az)$.
This proves \eqref{eq:adjacent} and hence \eqref{eq:BtoI}.
A saturated site may split, so the growth factor alone would
not account for this step.

\subsection{Removing the independent shortfall}
We next prove
\begin{equation}\label{eq:ItoP}
 \log I_n(a)\ge\Phi_n(na)-O(K).
\end{equation}
The case $\ell\ge n$ follows from $I_n(a)\ge1$ and
$\Phi_n(na)\le na$. Otherwise put $m=n-\ell$. Choose a minimizer $q$ of
$qma+\ps_m(q)$ on $[0,1]$ and use the terminal tilt
\[
 \frac{dQ}{dP}=\exp\{(1-q)L_m-\ps_m(q)\},\qquad
 L_j=-\log p_j(Y_j).
\]
At an interior minimum $\E_Q L_m=ma$. At $q=0$ it is at most
$ma$, and at $q=1$ at least $ma$.

\paragraph{The one-step bridge.}
Given $Y_j=y$, the tilt leaves the law of the past unchanged
relative to that conditioning under $P$. Indeed its conditional
mean given the whole prefix depends only on $y$, by independence
of the future under $P$. In particular
\begin{equation}\label{eq:bridge}
 Q(X_j=g\mid Y_j=y)=\frac{\mu(g)p_{j-1}(yg^{-1})}{p_j(y)},
 \qquad
 \E_Q[e^{L_{j-1}-L_j}\mid Y_j=y]\le1 .
\end{equation}
In the expectation the probability ratio cancels, leaving the sum
of $\mu(g)$ over possible predecessors. Upward jumps of $L$ are
bounded by $C$. By Markov's inequality and a union bound, except
on a set of $Q$-mass less than $1/[4(Cm+1)]$, all absolute jumps
are $O(\log(n+2))$. One can use a cutoff
$C+\log(8(n+1)(Cm+1))$.

Bin $L_j$ by its integer part at each prefix length $0\le j\le m$.
Discard words visiting any bin of $Q$-mass less than
$[8(Cm+1)(m+1)(Cm+2)]^{-1}$ at its indicated length. The total
discarded in this step is at most $1/[8(Cm+1)]$.
Since $0\le L_m\le Cm$, whenever $\E_Q L_m\ge ma$ the event
$L_m\ge ma-1$ has probability at least $1/(Cm+1)$, by bounding
the mean on its complement. Likewise $\E_Q L_m\le ma$ gives
$Q(L_m\le ma+1)\ge1/(Cm+1)$. Thus words satisfying each
applicable test remain.

\paragraph{Complementary prefix lengths.}
In the interior take retained high and low words $w^+,w^-$
satisfying the respective tests. Slide $i$ from $0$ to $m$ in
$L_i(w^+)+L_{m-i}(w^-)$. The sum starts at most $ma+1$ and
ends at least $ma-1$. Its neighboring differences are logarithmically
bounded. We obtain lengths $i,j=m-i$ and two bins visited at those
lengths whose lower edges $u,v$ have sum
$T=ma+O(\log(n+2))$. At $q=0$ take just the low word at length
$m$ and the empty prefix, giving $T\le ma+1$. At $q=1$ take the
high word and the empty prefix, giving $T\ge ma-2$. In all cases
\begin{equation}\label{eq:tiltineq}
 qT+\min(0,ma-T)\ge qma-O(\log(n+2)).
\end{equation}

\paragraph{Counting the endpoints.}
For a prefix endpoint $x$ with $L_i\in[u,u+1)$, subadditivity of
information and the original independent suffix imply
\[
 Q(Y_i=x)\le p_i(x)^q e^{\ps_j(q)-\ps_m(q)}
 \le e^{-qu+\ps_j(q)-\ps_m(q)}.
\]
Each chosen bin has inverse polynomial $Q$-mass under the full tilt
before discarding any paths. Take the full sets $E,F$ of endpoints
in these bins. Applying this bound to each bin separately gives
\[
 \log(|E|\,|F|)\ge
 2\ps_m(q)-\ps_i(q)-\ps_j(q)+qT-O(\log(n+2))
 \ge\ps_m(q)+qT-O(K)
\]
by \eqref{eq:add}. Join the two endpoint sets with
common connector length and padding as before. There are still at
least $\exp\{\ps_m(q)+qT-O(K)\}$ distinct sites, each with
probability at least $e^{-T-2-C\ell}$. Their clipped mass gives
\[
 \log I_n(a)\ge\ps_m(q)+qT+\min(0,ma-T)-O(K)
             \ge\Phi_m(ma)-O(K).
\]
Subadditivity gives $\Phi_n(na)\le\Phi_m(ma)+\ell(s+\log|S|)$.
This proves \eqref{eq:ItoP}. The construction uses the ordinary
law after selecting the two bins. No independence of prefixes
chosen by the sliding procedure is required.

\subsection{Recovering all orders}
Equations \eqref{eq:BtoI}, \eqref{eq:ItoP} and
\eqref{eq:sandwich} give \eqref{eq:finiteclip} at the same $n$.
The two constructions estimate separate quantities at that length.
For $0\le\alpha\le1$ one has
\begin{equation}\label{eq:dual}
 \max_{0\le v\le ns}\{\alpha(ns-v)+\Phi_n(v)\}
       =\min_{\alpha\le q\le1}(qns+\ps_n(q)).
\end{equation}
Testing any $q\ge\alpha$ gives the upper bound. If a global
minimizer of $qns+\ps_n(q)$ lies in $[\alpha,1]$, take $v=ns$.
Otherwise the constrained minimum is at $\alpha$ and
$v=-\ps_n'(\alpha)\in[0,ns]$ makes $\alpha$ minimize
$qv+\ps_n(q)$ by convexity. The finite sum over positive
probabilities is differentiable even at the endpoints.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:noloss}]
Use \eqref{eq:finiteclip} in \eqref{eq:dual} and apply
Theorem~\ref{th:transfer}. Uniform convergence in \eqref{eq:pressure}
gives the claim for sublinear cost. For a quantitative replacement
by limiting pressure, assume \eqref{eq:join} also holds at every
$2^j n$, $j\ge1$. Then \eqref{eq:add} at these doubled scales
gives, uniformly in $q$,
\begin{equation}\label{eq:telescope}
 0\le\ps_n(q)-n\ps(q)
 \le O\left(\sum_{j\ge1}2^{-j}K_{2^jn}\right).
\end{equation}
Indeed telescope $2^{-j}\ps_{2^jn}(q)$. Logarithmic costs remain
logarithmic. Costs of order $n^\eta\log(n+2)$ also retain their
order for $0<\eta<1$. The rapid decay
implication is given next.
\end{proof}

\section{Geometric sources of the product bound}\label{sec:geo}

\subsection{Rapid decay and bounded insertions}
Suppose a length function on $G$ gives the bound
$\|f*g\|_2\le K(R)\|f\|_2\|g\|_2$ when $f$ is supported in the
radius-$R$ ball, for finitely supported functions. Rapid decay
means such a bound with $K(R)$ polynomially bounded. With step
length at most $R_0$, Sapir's expansion inequality
\cite[Proposition 4.1]{Sapir} follows here by
\[
 |E|\,|F|=\|\ind_E*\ind_F\|_1
 \le |EF|^{1/2} K(nR_0) (|E|\,|F|)^{1/2}.
\]
Thus \eqref{eq:join} holds with $\ell_n=0$ and
$d_n=2\log K(nR_0)$, proving the rapid decay assertion.
The calculation requires only the two-indicator bound on reachable
sets. Neither symmetry nor semigroup generation is needed.

For a finitely generated acylindrically hyperbolic group, Schesler
\cite[Definition 2.3 and Corollary 5.11]{Sch} gives a map
$(g,h)\mapsto g f(g,h)h$ with $f(g,h)$ in a fixed finite ball and
fiber cardinality $O(n+1)$ on pairs in balls of radius $O(n)$.
If $S$ generates as a semigroup, each of these finitely many
insertions has a positive word of bounded length. Counting the
image of $E\times F$ proves \eqref{eq:join} with $\ell_n=O(1)$
and $d_n=O(\log(n+2))$. Hence the logarithmic conclusions hold
also for these walks.

\subsection{A shift between two lamp configurations}
\begin{proposition}\label{prop:plane}
Let $A,B$ be finitely generated, and write $V(r)$ for the volume
of a word ball in $B$. If
\[
 \log V(r)=o(r),\qquad V(r)/r\longrightarrow\infty ,
\]
then every finite semigroup-generating support in $A\wr B$
satisfies \eqref{eq:join} with $K_n=o(n)$. For $B=\Z^D$,
$D\ge2$, the error against $n\calP_\alpha(s)$ in
\eqref{eq:finitepower} can be taken to be
$O(n^{(D+1)/(2D)}\log(n+2))$.
\end{proposition}

\begin{proof}
Use standard symmetric base moves and single-site lamp generators.
Fix representatives of length at most $N=O(n)$ for the input
elements $(f,x),(g,y)$ in $S^{\le n}$, with $N$ proportional to
$n$. A pure base translation $z$ of length at most $L$ has an
$S$-word of length $O(L)$ by semigroup generation. The joined
output is
\[
 (f\cdot\tau_{xz}g,xzy),\qquad
 (\tau_{xz}g)(u)=g((xz)^{-1}u).
\]
Encode the first path by successive base positions every $k$
standard steps, including its end and using pauses to pad to $N$.
By recording successive displacements the log cost is at most
$(N/k+2)\log V(k)$. The union $U$ of the radius-$k$ balls about
these positions contains $\supp f$ and has size at most
$M=\lceil N/k+2\rceil V(k)$.

A lamp update of the second path at $u$ lands at $xzu$, injective
in $z$. Averaging over the $L$-ball chooses a $z$ such that at
most $r=\lfloor NM/V(L)\rfloor$ second updates land in $U$.
Record $z$ and the ordered list of these updates at each site in
a fixed order of sites, even if their product cancels. For $b$
lamp generators, enlarged to at least one, there are at most
\[
 V(L)\binom{M+r}{r}b^r
\]
possibilities beyond the first path record, by counting list
lengths. From the record we know $x,z$, hence recover $y$.
Outside $U$ the output gives the translated second configuration,
and inside $U$ the lists give it. Right division recovers $f$,
and undoing the translation recovers $g$. This bounds the number
of pairs per output by the number of records, with no commutativity
assumption on either factor.

For fixed $k$ and $L=\lfloor\epsilon N\rfloor$, $\epsilon>0$,
one has $M=O_k(N)$, $r=o_{k,\epsilon}(N)$. The log binomial is
$o(N)$ by $\binom{M+r}{r}\le(e(M+r)/r)^r$ for $r>0$.
Also $\log V(L)=o(N)$. Letting $k$ increase and $\epsilon$
decrease by a diagonal choice proves sublinear costs.
For $\Z^D$ choose $k\asymp N^{(D-1)/(2D)}$, $L\asymp N/k$.
Now $M=O(Nk^{D-1})$ and $r=O(N/k)$, since
$k^{2D}\asymp N^{D-1}$. The stated bound follows from
\eqref{eq:telescope}.
\end{proof}

Even for binary lamps this use of growing insertions has content.
With the standard symmetric moves and toggle over $\Z^D$, take
$E=F$ to be all configurations in a side-$k$ box containing zero,
with final base position zero. A traversal by successive rows
and a return show that $E\subset S^{\le n}$ for $n=O(k^D)$.
An insertion of length $\ell$ keeps both configurations and all
its own writes in the box enlarged by $\ell$ on each side. Therefore
\[
 |E S^{\le\ell}F|\le(2\ell+1)^D\,2^{(k+2\ell)^D},
 \qquad |E|\,|F|=2^{2k^D}.
\]
For $\ell=o(k)$ the loss in \eqref{eq:join} must be at least
$(\log2-o(1))k^D$. This excludes bounded insertions on the plane
at sublinear log loss and excludes the sublinear-cost criterion
altogether on the line for this support.

\section{Symmetry without pressure equality}\label{sec:sym}

We finish with a symmetric law for which the empirical limits agree
and pressure is too large. The space is a direct product of two
line lamplighters $(\Z/2\wr\Z)^2$, with a separate edge field on
each axis. Proposition~\ref{prop:plane} concerns one field indexed
by the whole plane. We use conditional uniformity on an interval,
as in the switch--walk--switch calculation of Golubeva, Pan and
Tamuz \cite[Theorem 3.5]{GPT}. Competing directions in span and
radial large deviations have a related convexification phenomenon
in Akopyan and Vysotsky \cite[\S2.2 and Example 3.1]{AV}.

Choose a pair of base increments by the following law, then choose
the sign of $X$ uniformly within the pair.
\[
\begin{array}{c|cccc}
 \text{pair}&\pm(1,1)&\pm(2,-2)&\pm(1,0)&\pm(0,1)\\ \hline
 \text{probability}&25/33&4/33&2/33&2/33
\end{array}
\]
Independently add a fresh fair bit on every unit edge crossed in
each coordinate. Inversion translates the traversed segments into
the reverse ones with the same bit law. Thus the law is symmetric.
Axis moves with zero bits and with a single bit give translations
and isolated toggles, proving semigroup generation.

Write $D=\log2$, $M(v)=\E e^{v\cdot X}$, and let $M_+,M_-$ be
the restrictions $M(\lambda\eta)$ to $\eta=(1,1),(1,-1)$,
respectively. Then
\[
 \begin{aligned}
 33 M_+(\lambda)&=25\cosh(2\lambda)+4+4\cosh\lambda,\\
 33 M_-(\lambda)&=25+4\cosh(4\lambda)+4\cosh\lambda.
 \end{aligned}
\]
On either signed axis the numerator is
$27\cosh\lambda+4\cosh(2\lambda)+2$. This is at most both
diagonal numerators. Subtract and use
$\cosh(2\lambda)-1\ge4(\cosh\lambda-1)$ and
$\cosh(4\lambda)-\cosh(2\lambda)\ge12(\cosh\lambda-1)$
from the power series. Set
\[
 P_\pm(q)=q\log M_\pm((1-q)D/q)\quad(0<q\le1)
\]
and use their continuous values at zero.

\begin{proposition}\label{prop:sym}
For this law $\ps(q)=\max_\pm P_\pm(q)$. In both experiments,
almost surely uniformly for $0\le\alpha\le1$,
\begin{equation}\label{eq:sym}
 \log U_n(\alpha)
   = n\max_{\sigma=+,-}\min_{\alpha\le q\le1}
             \{qs+P_\sigma(q)\}+O(\log(n+2)).
\end{equation}
For $\rho=6$ and $0\le\alpha<1/2$ the common rate is strictly
smaller than $\calP_\alpha(s)=\frac12\log(6\cdot497/264)$.
It equals $\calP_\alpha(s)$ for $1/2\le\alpha\le1$.
\end{proposition}

\begin{proof}
Partition base histories by final position and, in each coordinate,
both extremes and their first times. There are polynomially many
classes. In a class of probability $w$ let $R$ be the sum of the
two spans. The endpoint is uniform on $2^R$ sites, since every
edge in either span receives a fair bit and distinct edges use
disjoint bits. Each span is a signed displacement between its
two extreme times, with arbitrary sign for zero span. Call the
resulting sign vector $\eta$ and identify it up to simultaneous
negation with $\sigma=+$ or $-$. At a given time the active vector
is $\eta$, a signed axis, or zero. Hence
\[
 w e^{\lambda R}\le M_\sigma(\lambda)^n,\qquad\lambda\ge0.
\]
Indeed use the fixed intervals and signs of the class in the
exponential, then drop the class restriction before multiplying
the one-step expectations. The axis bounds apply at partially
overlapping intervals.

Taking $\lambda=(1-q)D/q$ gives
$w^q 2^{(1-q)R}\le e^{nP_\sigma(q)}$. The power sum of $p_n$
is at most the sum of the class power sums. Conversely, for either
full sign vector,
$M_\sigma(\lambda)^n\le\E e^{\lambda R}\le
(\#\text{classes})\max w e^{\lambda R}$, since the total span
dominates the signed terminal displacement. The power sum of $p_n$
dominates any single class power sum. This proves the formula for
$\ps$ by taking rates, including $q=0$ by continuity.
For the empirical upper bound in \eqref{eq:major}, the site function
$z\mapsto\min(z,z^\alpha)$, set to zero at zero, is subadditive
by concavity. Bound it on each class by $z^q$, choosing $q$ separately
for the two signs. This proves the upper bound in \eqref{eq:sym}.

For the lower bound fix a sign vector $\eta$. Let $p$ be the base
increment law. For a probability vector $u$ on its support put
$I(u)=\KL(u\Vert p)$ and $v(u)=D\eta\cdot\E_u X$. We have
\begin{equation}\label{eq:type}
 \min_{\alpha\le q\le1}(qs+P_\sigma(q))
  =\max_u\{s-I(u)-(1-\alpha)(s-I(u)-v(u))_+\}.
\end{equation}
Indeed for fixed $q$ the left objective is the maximum of
$q(s-I(u))+(1-q)v(u)$ by the finite exponential tilt formula.
For $q>0$ its unique maximizing law is proportional to
$p(X)e^{(1-q)D\eta\cdot X/q}$. At zero take $p$ conditioned on
maximal projection, the limit of these laws. The derivative in $q$
of the maximum equals $s-I(u)-v(u)$ at the maximizing law, also
from the right at zero by continuity of these laws and the secant
bounds from the two optimizers. At a minimizing $q$ the slope
condition therefore makes this same law optimal for the max-min,
whose inner minimum is the right objective in \eqref{eq:type}.
The case $\alpha=1$ is immediate.

Round a maximizing law to frequencies $u'$ of denominator $n$
with errors at most $1/n$, by rounding down and distributing the
remaining units. The objective changes by $O(\log(n+2)/n)$
uniformly by the modulus of $x\log x$. Write
$I'=I(u')$, $z=I'+v(u')$, and on the positive support of $u'$
assign a letter score
\[
 \ell(X)=\log(u'(X)/p(X))+D\eta\cdot X .
\]
Keep the length-$n$ base words of this type for which every suffix
of length $j$ has total score at least $jz$. At least $1/n$ of the
type qualifies. Reverse a word, rotate after a minimum of its
partial sums of $\ell-z$ (the total is zero), then reverse back.
Every cyclic orbit therefore contains a qualifying word.
All words of the type have equal probability, so by the multinomial
formula and Stirling's bounds the retained event $E$ has probability
at least $\exp(-nI'-O(\log(n+2)))$.

Given any prefix leaving $j$ steps and a target, the probability
of completing in $E$ at that target is at most $e^{-jz}$.
Indeed keep just the suffix support and score tests. Change the
remaining base law to $u'$, gaining the density
$\prod p(X)/u'(X)$. Given this base suffix the lamp probability
at the required displacement is at most
$\exp(-D\eta\cdot\sum X)$ by span domination. Together these pay
the full score. Thus $r\ind_E$ with $r=e^{-n(s-z)_+}$ satisfies
all prefix caps. Testing $r^{-\alpha}m_n^\B(r)$ gives precisely
the lower exponent in \eqref{eq:type} up to logarithmic error in
the raw log. Maximize over signs and use Theorem~\ref{th:transfer}.

Finally at $q=1/2$ both diagonal moments at $\lambda=D$ equal
$497/264$. The derivatives in $t$ of $P_\pm(1-t)$ at $1/2$ are
\[
 -\log(497/264)+2\log2\cdot\frac{774}{497},
 \qquad
 -\log(497/264)+2\log2\cdot\frac{1044}{497}.
\]
They straddle $\log6$ strictly, equivalently
$44^{497}2^{1548}<497^{497}<44^{497}2^{2088}$.
The maximum after adding $(1-t)s$ is minimized at the crossing
by convexity, while each individual function decreases in one
of the two directions from it. Both directions are available
when $\alpha<1/2$. This proves strictness. The two distinct
slopes give $q_*=1/2$ as the unique pressure minimizer at zero
order, so Corollary~\ref{cor:extent} gives the remaining equality.
\end{proof}

\clearpage
\section*{What the comparisons decide}
For the ordered lamps of Theorem~\ref{th:gaps}, the two thresholds
satisfy $\alpha_0<a_*<q_*<1$. The first three rows follow from
Corollaries~\ref{cor:plateau} and~\ref{cor:extent}. All rows concern
limits.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Setting and orders & Raw rates\\
\midrule
Ordered lamps, $0\le\alpha<a_*$
 & $b_\alpha^+<i_\alpha=b_\alpha^-<\calP_\alpha(s)$\\
Ordered lamps, $a_*\le\alpha<q_*$
 & $b_\alpha^+=b_\alpha^-=i_\alpha<\calP_\alpha(s)$\\
Ordered lamps, $q_*\le\alpha\le1$
 & $b_\alpha^+=b_\alpha^-=i_\alpha=\calP_\alpha(s)$\\
\midrule
Proposition~\ref{prop:sym}, $\rho=6$, $0\le\alpha<1/2$
 & $b_\alpha^+=b_\alpha^-=i_\alpha<\calP_\alpha(s)$\\
Sublinear cost in Theorem~\ref{th:noloss}, $0\le\alpha\le1$
 & $b_\alpha^+=b_\alpha^-=i_\alpha=\calP_\alpha(s)$\\
\bottomrule
\end{tabular}
\end{center}
For fixed $\alpha<1$, the entropy gaps are the corresponding raw
gaps divided by $1-\alpha$. The uniform estimates on raw logarithms
do not give uniform entropy errors as $\alpha$ tends to one.

Theorem~\ref{th:orient} leaves open whether symmetry alone forces
$o(n)$ loss at every length on the occupancy plateau. A proof of
existence of the branching occupancy rate would suffice there.
Theorem~\ref{th:line} gives such existence for one ordered base.
It would be useful to know which other groups admit a way to
preserve the relative products at intermediate cuts while repeating
a long piece of path. Another question is whether a pressure corner
strictly below order one occurs for a walk on a group of rapid decay.

\paragraph{AI disclosure.}
{\small This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.\par}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\raggedright
\bibitem{AV}
A. Akopyan and V. Vysotsky,
\emph{Large deviations of convex hulls of planar random walks and
Brownian motions}, \arxiv{1606.07141v4}.

\bibitem{BF}
J. Barral and D.-J. Feng,
\emph{Projections of planar Mandelbrot measures},
\arxiv{1605.09083v1}.

\bibitem{BKKS}
J. Brieussel, R. Kaiser, M. Kl\"otzer and E. Sava-Huss,
\emph{Phase transition for the asymptotic entropy of branching
random walks on groups}, \arxiv{2607.20097v3}.

\bibitem{BZ}
J. Brieussel and T. Zheng,
\emph{Speed of random walks, isoperimetry and compression of
finitely generated groups}, \arxiv{1510.08040v2}.

\bibitem{FKS}
N. Fellin, M. Kl\"otzer and E. Sava-Huss,
\emph{Asymptotic R\'enyi entropies of branching random walks on
groups}, \arxiv{2612.37150v1}.

\bibitem{FS}
J. Frisch and E. Silva,
\emph{The Poisson boundary of wreath products}, \arxiv{2310.10160v4}.

\bibitem{Above}
Mark Gladden - Astra 6.3,
\emph{Prescribing the corners of asymptotic R\'enyi entropy for
group walks}, \href{https://hexagonmath.org/pdf/2612.08175}{Hexagon
Math 2612.08175}.

\bibitem{GPT}
K. Golubeva, M. Pan and O. Tamuz,
\emph{Asymptotic R\'enyi entropies of random walks on groups},
\arxiv{2307.15827v4}.

\bibitem{Lind}
C. Lindorfer,
\emph{A general bridge theorem for self-avoiding walks},
\arxiv{1902.08493v2}.

\bibitem{PP}
R. Pemantle and Y. Peres,
\emph{Galton--Watson trees with the same mean have the same polar
sets}, \arxiv{math/0404053v1}.

\bibitem{Sapir}
M. Sapir, \emph{The Rapid Decay property and centroids in groups},
\arxiv{1405.0757v4}.

\bibitem{Sch}
E. Schesler, \emph{The relative exponential growth rate of subgroups
of acylindrically hyperbolic groups}, \arxiv{1611.06393v2}.
\end{thebibliography}
\end{document}